\documentclass[twoside,a4paper,11pt]{article}

\usepackage[margin=24mm,top=24mm,bottom=24mm,headheight=17pt,headsep=14pt]{geometry}
\usepackage{fix-cm,amsmath,amsthm,amssymb,mathtools,mathrsfs,enumitem,xcolor,fancyhdr,microtype,needspace}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{libertinus-type1}
\usepackage{titlesec}

\usepackage[unicode,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{111111}
\definecolor{teal}{HTML}{173D5C}
\definecolor{slate}{HTML}{303840}
\hypersetup{colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,
pdfauthor={Zhu Zhengkang},pdftitle={Rigidity of the strict determinant and the Iwasawa main conjecture for ordinary CM fields},pdfsubject={Proposed proof of the ordinary CM main conjecture},
pdfkeywords={Iwasawa theory, CM fields, Katz p-adic L-functions, Selmer determinants, Fitting ideals, characteristic ideals}}
\setlist{leftmargin=2.25em,topsep=4pt,itemsep=2pt,parsep=1pt}
\bookmarksetup{depth=2}

\titleformat{\section}{\Large\bfseries}{\thesection.}{.55em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt}{8pt}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt}{5pt}
\theoremstyle{definition}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{ordinaryinput}{Ordinary input}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\ann}{\operatorname{Ann}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\G}{\Gamma}
\newcommand{\La}{\Lambda}
\newcommand{\m}{\mathfrak m}
\newcommand{\qq}{\mathfrak q}
\newcommand{\ra}{\mathfrak a}
\newcommand{\rr}{\mathfrak r}
\newcommand{\T}{\mathbb T}
\newcommand{\B}{\mathcal B}
\newcommand{\E}{\mathcal E}
\newcommand{\eps}{\epsilon}
\newcommand{\co}{\overline{\Sigma}}
\newcommand{\OO}{\mathcal O}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{mainresult}{Proposed theorem}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Art}{\operatorname{Art}}

\newcommand{\HT}{\operatorname{HT}}
\newcommand{\Tw}{\operatorname{Tw}}

\newcommand{\wh}{\widehat}
\newcommand{\one}{\mathbf 1}

\newcommand{\vp}{\varpi}

\newcommand{\act}{\mathop{\rm R}\nolimits}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\newcommand{\cN}{\mathcal N}

\begin{document}
\setlength{\abovedisplayskip}{7.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7.5pt plus 2pt minus 3pt}
\setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}

\thispagestyle{plain}
\begin{center}
\vspace*{0pt}
{\fontsize{20}{24}\selectfont\bfseries Rigidity of the strict determinant and the\\Iwasawa main conjecture for ordinary CM fields\par}
\vspace{6pt}
{\large Zhu Zhengkang\par}
\vspace{1pt}
{\small\href{mailto:zhuzhk25@stu.xjtu.edu.cn}{zhuzhk25@stu.xjtu.edu.cn}\qquad\href{https://orcid.org/0009-0001-9898-0005}{ORCID 0009-0001-9898-0005}\par}
\vspace{1pt}
{Revised 30 December 2026\par}
\end{center}
\smallskip
\begin{list}{}{\setlength{\leftmargin}{1.75em}\setlength{\rightmargin}{1.75em}}\item[]\small
\textbf{Abstract. }Let $M/F$ be a CM quadratic extension in which every prime of $F$ above $p$ splits. We propose a proof of the multivariable Iwasawa main conjecture for an ordinary CM type over the compositum of the cyclotomic and all anticyclotomic $\mathbf{Z}_p$-extensions of $M$. We allow $p=2$ and absolute ramification at $p$. The argument rests on a rigidity theorem for strict Selmer determinants. Under balanced local conditions and a local rank bound, a compatible family with the prescribed Euler relations and a nonzero base element generates the determinant ideal if it divides the determinant for every finite label and set of omissions. The proof evaluates a Selmer group and its dual at the same auxiliary primes and varies their inertia groups with a single parameter. In the CM case, we use one ordinary line to obtain the divisibility. We give a zeroth Fitting ideal formula for the strict module over a finite abelian $p$-group ring and a characteristic ideal formula for the maximal character quotient at every finite-order character. The Katz measure counts each root-of-unity orbit once and retains the prime-to-$p$ part of the unit index.\par\smallskip
\begingroup\raggedright\textit{Keywords.} Iwasawa main conjecture, CM fields, strict Selmer groups, Katz $p$-adic $L$-functions, Fitting ideals, Eisenstein congruences.\par\endgroup
\end{list}

\section*{Introduction}\phantomsection\addcontentsline{toc}{section}{Introduction}
We study two ideal equalities for ordinary CM fields. The first retains the action of a finite abelian $p$-group. The second describes the maximal quotient at each finite-order character. When $p$ divides the group order, the characterwise formulas alone need not determine the integral ideal. We use the freedom to vary the finite group in the first formula to rule out extra factors in the strict Selmer determinant.

At $p=2$ we work with the actual image in the product of the cyclotomic and anticyclotomic quotients. We keep the integral normalization in Section~\ref{sec:katz} throughout. The automorphic argument follows the strategy of Eisenstein congruences on $U(2,1)$ developed by Hsieh~\cite{Hsi14}.

At an extra zero the strict Selmer problem and its dual both have
nullity $r$. Choose $r$ primes evaluating both solution spaces
perfectly. Give all their inertia groups the same parameter $1+t$.
Up to one denominator the first evaluation leaves just the $r$
new local primitives and the second shows that $t$ kills them.
The determinant has order $r$. An extra factor would raise this to
at least $r+1$.

Theorem~\ref{th:rigid} makes this argument for totally imaginary fields
with balanced local conditions and a local rank bound.
We propose the following application. The coefficient rings and
the representing modules are specified in Section~\ref{sec:rigidity}.

\begin{mainresult}
Let $M/F$ be CM and let every prime over $p$ in $F$ split in $M$.
Choose a side $\Sigma$ at each pair. Put $\G=\Gal(M_\infty/M)$ for the
compositum of the cyclotomic and all anticyclotomic $\Z_p$-extensions,
$a:G_M\to\G$, $\La=O[[\G]]$. For a finite character $\rho$ of order
prime to $p$, any homomorphism $\delta:G_M\to\Delta$ to a finite
abelian $p$-group and common omissions $S$ as below, put
$\Theta=\rho[\delta][a]$. Let $P^S$ be the pushforward by $\Theta$
of the measure in \eqref{eq:katz-moment}, counting each root-of-unity
orbit once and retaining the prime-to-$p$ part of the unit index. Then
\[
     \operatorname{Fitt}_{0,\La[\Delta]}Y^S(\Theta)=(P^S),\qquad
     \operatorname{char}_{\La} X_\theta(M_\theta M_\infty)=(P_\theta).
\]
Here the first module is strict at $\bar\Sigma\cup S$ with specified
primitives. In the second equality $\theta$ is any finite character,
$M_\theta$ its field and $X_\theta$ the maximal character quotient of
the abelian pro-$p$ Galois module allowing ramification only above
$\Sigma$, by $[g]\mapsto\theta(g)[a(g)]$. The omissions in $P_\theta$ are at the actual conductor.
We allow $p=2$ and absolute ramification.
\end{mainresult}

The two entries in the third column of an ordinary congruence explain
the proof. One is dual to the character testing purely cyclotomic
factors of $P$. The other is the Tate dual required by finite duality.
Corollary~\ref{cor:recover} recovers the two strict modules from
this column on the surviving divisors. No logarithmic independence
conjecture or auxiliary main conjecture enters the argument.

\section{Rigidity of the strict determinant}\label{sec:rigidity}
First let $M$ be \emph{any} totally imaginary field of degree $2d$.
Partition the primes above $p$ into $\Sigma,\Sigma'$ of total local
degree $d$ each. Let $a:G_M\twoheadrightarrow\G\simeq\Z_p^h$ be
unramified outside $p$, with the cyclotomic $\Z_p$-extension as a
quotient and each $p$-adic decomposition image of rank at least two.
No involution of $M$ is assumed. Fix a finite character $\rho$ of order
prime to $p$. Allow arbitrary continuous maps of groups $\delta:G_M\to\Delta$ to
finite abelian $p$-groups and all finite sets $S$ away from $p$ containing
the ramification of $\rho,\delta$ there. Put
\[
 \La=O[[\G]],\quad R=\La[\Delta],\quad \Theta=\rho[\delta][a],
 \quad J=\Sigma'\cup S,\qquad J^\dagger=\Sigma .
\]
Work first over the integers $O_0$ of a finite $p$-adic field containing
the finite data. Then extend scalars to the integers $O$ of a finite
extension of $\Frac W(k)$, $k=\overline{\F}_p$, with uniformizer
$\varpi$. We allow further finite coefficient extensions.
Write $\eps$ for the cyclotomic character and use geometric Frobenius.

In the next lemma use $R$ over $O_0$. For $R$-modules $U$ of finite cardinality
define $\Hom_R(Y,U)$ to be the space of continuous cocycles
$z:G_{pS}\to U(\Theta)$, unramified outside $pS$, with local primitives
\[
 z(g)=(\Theta(g)-1)b_v\quad(g\in G_v,\ v\in J),\qquad b_{v_0}=0
\]
at a fixed $v_0\in\Sigma'$. Equivalently take pairs modulo common coboundaries.
Use $(\eps\Theta^{-1},J^\dagger)$ for $Y^\dagger$.
These modules are finitely generated and commute with base change.
Indeed on the kernel of the residual action only the maximal pro-$p$
quotient matters. It is topologically finitely generated by Kummer theory
and finiteness of the class group. Values on generators, coset representatives
and the local primitives give finite coordinates. All relations are linear,
so finitely many suffice.

\begin{lemma}
Some square matrix $B$ presents $Y$ by rows and $B^t$ presents $Y^\dagger$
by rows. Thus $D=\det B$ generates both Fitting ideals. Adding an extra
unramified strict place $l$ multiplies $D$ by $1-\Theta(\Fr_l)$ up to a unit.
\end{lemma}
\begin{proof}
Write $h^i$ and $h^i_v$ for the lengths of global and local cohomology
of $U(\Theta)$. Its Tate dual is $U^\vee(\eps\Theta^{-1})$ with
$(r\lambda)(x)=\lambda(rx)$ on the additive dual.
Finite \href{https://www.jmilne.org/math/Books/ADTnot.pdf\#page=65}{Poitou--Tate duality (Milne, ADT I.4.10)} gives
$\ell\Hom_R(Y,U)=\ell(Y^\dagger\otimes_R U)$, with $\ell=\log_p|\cdot|$.
Indeed the images of global $H^1$ are exact orthogonal complements, the
primitives contribute $\sum_{v\in J}h^0_v-h^0$ on the first side and
the analogous term on the second. Global and $J$-local Euler characteristics
(Milne, ADT I.5.1 and I.2.8)
agree since $\sum_{v\in J,\ v\mid p}[M_v:\Q_p]=d$. The remaining difference is
$h^2-\sum_v h_v^2+h^{0,*}-\ell\ker(H^{1,*}\to\oplus_v H^{1,*}_v)=0$
by the final exact sequence. Stars denote Tate dual coefficients.

For a minimal set of $s$ relations on $n$ generators,
$V=\coker(B:R^n\to R^s)$ therefore satisfies
$\ell(V\otimes U)=\ell(Y^\dagger\otimes U)+(s-n)\ell U$.
These lengths determine a finitely generated module over the small complete ring.
Dualizing gives counts of maps to finite targets, hence counts of
surjections by induction on target size. The finite reductions are
mutually surjective, and compactness gives compatible isomorphisms.
If $s>n$, then $V$ splits off $R^{s-n}$, contradicting minimality.
Pad with zero rows to $s=n$ and apply the same argument.
At $l$, strictness kills inertia and leaves a single new generator $b_l$
and the relation $z(\Fr_l)+(1-\Theta(\Fr_l))b_l=0$.
\end{proof}

\subsection*{An Euler distribution cannot divide properly}
Call a collection $P$ of integral elements compatible if it respects
quotients and specialization of the finite labels and has the same
extra Euler factors as $D$, always up to units. The element on the
unlabelled branch at the actual conductor of $\rho$ is denoted by $P_\rho$.

\begin{theorem}\label{th:rigid}
If $P_\rho\ne0$ and $P\mid D$ for all labels and omissions, then
$(P)=(D)$ for all of them.
\end{theorem}
\begin{proof}
Write $D=PQ$. Every $Q$ augments to $Q_\rho$ up to a unit, by
cancellation of $P_\rho$ and the common Euler factors. Those factors
are nonzero since cyclotomic Frobenius has infinite order.
It suffices by locality to show that $\bar Q_\rho$ is a unit of
$k[[\G]]$. Otherwise take a prime $\qq$ of height at most one
containing it, using $(0)$ if $\bar Q_\rho=0$. Set
\[
 A=k[[\G]]/\qq,\quad K=\Frac A,\qquad
 V=\ker B,\quad V^\dagger=\ker B^t\quad\text{over }K .
\]
Here we use the unlabelled branch at the actual conductor. Both spaces
have dimension $r>0$. At each strict place the corresponding action
is nontrivial, by actual ramification away from $p$ and the rank bound
at $p$. Two independent group differences cannot lie in $\qq$, as is
seen on an open sublattice containing them as basis vectors.

\par\smallskip\noindent\textbf{Choose two evaluation isomorphisms at once.}
Fix $p^b>r$ and put $U=\ker(\rho,\eps\bmod p^b,a)$.
Every nonzero solution on either side gives a nonzero homomorphism on $U$.
Otherwise the cocycle descends to an abelian group and is a coboundary,
by commuting with an element acting nontrivially. Normalization and
local nontriviality then kill all the coordinates.
Here and below columns over $K$ are first scaled to lie in $A$.
The universal cocycle over $A$ comes from finite subrings at each
precision. We need no topology on $K$.
Choose $r$ elements $u_i$ of $U$ with evaluation invertible on both
spaces. Each successive choice avoids just two proper subgroups.
Take $h\in\ker(\rho,\eps\bmod p^b)$ with $[a(h)]\ne1$ in $A$,
possible since $\dim A>0$ and this kernel has open image in $\G$.
Replacing $u_i$ by $g_i=[h,u_i]$ multiplies the two evaluations by
$[a(h)]-1$ and $[a(h)]^{-1}-1$.

Let $Y_0$ denote the old module over $A$, generated by $n$ elements,
$z_0$ its universal cocycle and $Z^\dagger$ the evaluation matrix
on a $K$-basis of $V^\dagger$ with integral entries. Since $V=\Hom_A(Y_0,K)$,
clearing denominators gives one $s\ne0$ in $A$ such that
\begin{equation}\label{eq:clear}
 sY_0\subseteq\sum_i A z_0(g_i),\qquad s(Z^\dagger)^{-1}\in M_r(A).
\end{equation}
Fix $C=A/\m_A^j$ with $s^{2(r+1)(n+r)}\ne0$.
By \href{https://www.jmilne.org/math/CourseNotes/CFT.pdf\#page=173}{Chebotarev (Milne, CFT, Theorem 3.23)} realize the $g_i$ on both old actions and universal cocycles
at this precision by degree-one primes $l_i$ over distinct rational primes,
outside the bad set. Include $p^b$-th roots of unit generators and of
generators of principal powers of cyclic class group representatives.
Take lifts to the absolute group before forming commutators.
Both entries fix $\mu_{p^b}$, so they commute on the indicated roots.
Exclude the supports of the class representatives and choose
prolongations realizing the prescribed conjugacy representatives.
The residue symbols thus extend to independent rays of order $p^b$
ramified only at their own $l_i$ with full inertia there.
Use finite subrings first for all Galois tests and pairings, then extend
to $C$. The small coefficient image is finite and finitely many extra
coefficients generate a finite ring since $k$ is algebraic over $\F_p$
and $\m_C$ nilpotent.

\par\smallskip\noindent\textbf{Give all inertia groups one parameter.}
Send each new inertia generator to $1+t$ in $T=C[t]/t^{r+1}$.
The new analytic element lies in $(t^r)$. Indeed, first use separate
variables $t_i$ truncated in total degree $r$. Setting any $t_i=0$
gives the element for one fewer prime times an Euler factor with zero
constant term. Induct, since each monomial of degree below $r$ misses
some $t_i$, and then set all $t_i=t$.
The new quotient has constant term zero by augmentation at
$\qq$, so $Q\in(t)$, so the new strict module $Y_*$ has
$\operatorname{Fitt}_{0,T} Y_*=0$.

\par\smallskip\noindent\textbf{The two inclusions.}
Sending the new primitives $b_i$ to the standard basis and all other
data to zero gives $0\to X\to Y_*\to C^r\to0$. We claim
\begin{equation}\label{eq:pair}
                    \boxed{\ sX\subseteq tY_*,\qquad stY_*\subseteq tX.\ }
\end{equation}
Modulo $t$ the new primitives are free and the only extra relations on the old data
are the Frobenius evaluations. Hence
$X/tY_*=(Y_0/\sum_i A z_0(g_i))\otimes_A C$,
giving the first inclusion by \eqref{eq:clear}.
For the second all cocycle values and old primitives belong to
$X$. Thus the universal cocycle in $X/tX$ has the old action
and retains the tame values $tb_i$. Pair with each inflated
complementary column by $(x,a)\mapsto\lambda(ax)\in\F_p(1)$
for every additive functional $\lambda:X/tX\to\F_p$.
The old action and cyclotomic action are trivial at the new primes
at this precision.
At each old place one side is strict. At each new place the complementary
column is unramified. Global reciprocity therefore gives
\[
       (Z^\dagger)^t\operatorname{diag}(c_i)(t b_i)_i\in(tX)^r,
       \qquad c_i\in\F_p^\times ,
\]
by the perfect local tame--unramified pairing (Milne, ADT I.2.3--6).
The scalars depend only on the local generators. Now use \eqref{eq:clear}.
Reducing directly in $Y_*/tY_*$ would have lost all these tame values.

Together \eqref{eq:pair} give $s^2 X\subseteq tX$, whence
$s^{2(r+1)} X=0$. The old lifts and $t b_i$ generate $X$ modulo $tX$,
hence generate it. Consequently
\[
  0\ne s^{2(r+1)(n+r)} t^r
    \in \operatorname{Fitt}_{0,T}(X)\operatorname{Fitt}_{0,T}(C^r)
    \subseteq\operatorname{Fitt}_{0,T}(Y_*)=0 .
\]
This contradiction proves the theorem.
\end{proof}

\begin{proposition}\label{prop:norm}
Suppose $\bar P_\rho\ne0$. For every old finite character $\theta$
in the $\rho$-branch and every ray character $\eta$ of order $p$ ramified at a single
fresh prime of absolute degree one, it suffices that
\begin{equation}\label{eq:aux}
          P_{\theta\eta}\mid D_{\theta\eta}\qquad\text{in }\La[1/p]
\end{equation}
at the actual conductor. Here fresh means outside a prescribed finite set, which may depend
on the old character. Then $(D)=(P)$ integrally for all labels.
\end{proposition}
\begin{proof}
Add $m$ independent such rays with group $H=(C_p)^m$ by the class
field construction above. At each step exclude the finitely many
places forbidden by any of the previous characters.
Write $N=\sum_{h\in H}[h]$, let $E$ be the new Euler product and
normalize $P_H(1)=EP,\ D_H(1)=ED$ by augmenting $H$ alone.
Over $R[H]/(N)$ after inverting $p$, divisibility follows on each
character by using the last active new ray and treating the others as old.
This quotient is free over $R$. Modulo a uniformizer, filter by the
augmentation ideal of all finite labels. Each graded piece is free
over $k[[\G]]$ and $P_H$ acts by its nonzero reduced augmentation.
Thus its cokernel is $p$-torsion free and
$D_H=P_H Q_H+NB$ integrally, $B\in R$.
Augmenting gives $E(D-PQ_H(1))=p^m B$. The same filtration shows
that $E$ is regular modulo $p^m$. Hence
\[
       D=P Q_H(1)+p^m C_m,\qquad D_H=P_H Q_H+N E C_m .
\]
Intersect over $m$ and apply Theorem~\ref{th:rigid}. The high order
rays in its proof are now ordinary finite labels.
\end{proof}

\section{A criterion using a single ordinary line}\label{sec:transfer}
From here on $M/F$ is CM, $F$ totally real of degree $d$, the primes
above $p$ split in $M/F$ and $\Sigma$ selects one in each pair.
Take $\Sigma'=\co$ and $M_\infty$ the compositum of the cyclotomic
and all anticyclotomic $\Z_p$-extensions. Let $c$ denote complex
conjugation and write $C,N$ for the cyclotomic and anticyclotomic
quotients. Use the actual image $\G\subseteq C\times N$ and
$C_0=\ker(\G\to N)$. In additive notation $2C\subseteq C_0$
since $(1+c)\G=2C$. Fix $\jmath:\C\simeq\overline{\Q}_p$.

The decomposition image at every $w\mid p$ has rank at least two.
Indeed the rational relations on semilocal units come from global units
and lie in the plus space. Thus units on either chosen side inject
rationally into the minus quotient of rank $d$, and $\rk\G=d+1$.
For an independent unramified direction take the sum of the local norm
logarithms on a type avoiding $w$. It kills global units, and factors through
$\G$ since its sum with its conjugate is cyclotomic. On $w^h=(b)$
its Frobenius value up to sign is the logarithm of a type norm of $b$,
a $p$-adic unit of complex absolute value $(Nw)^{h/2}$, hence nonzero.

We state the inputs to separate this step from the construction of the
ordinary forms. For \eqref{eq:aux} choose the fresh split pair
away from both old conductors and twist on just one side. Fix
$\psi=\theta\eta$, $\Psi=\psi[a]$, $\Psi^\#=\eps(\Psi^c)^{-1}$,
and enlarge the omissions on both sides to a common conjugation-stable
set $S'$, giving $P',D'$. Write $G=G_{pS'}$ and put
\[
 \delta_1=\Psi^\#,\qquad \delta_2=1,\qquad
 \delta_3=\Psi\eps^{-1},\qquad \tau=\delta_1+1+\delta_3 .
\]
For the positive subgroup above set
\[
 S_+=O[[C_0]]\setminus\{0\},\quad
 \ra=\La\cap P'S_+^{-1}\La,\quad A_*=\La/\ra,\quad
 A_0=\im(O_0[[\G]]\to A_*),\qquad A=Q(A_0).
\]
$Q$ denotes the total quotient ring. We take $P'\ne0$ and seek $D'\in\ra$, so suppose
$\ra$ proper. Saturation retains entire prime powers. The ring $A_0$
is compact local and $p$-torsion free.

Choose lifts $h_w$ of $\operatorname{Art}_w(pu_w)$ to the local
decomposition groups, $w\in\Sigma$, using $(h_w^c)^{-1}$ opposite,
with $u_w$
sufficiently deep rational units, such that
$L_*=\prod_w\delta_3(h_w)$ differs from each competing product
$\prod_w\delta_{i_w}(h_w)$ by a unit of $A$.
Use powers of one deep rational unit. Modulo each height-one prime divisor
of $\ra$ the ratios $\delta_3/\delta_1$ on this unit are nontorsion
by positive saturation. At most one $\delta_3$ on these units can be
torsion, by independence of the minus directions. There the value at
$p$ is nontorsion by the independent unramified direction above.
Two independent directions times scalars cannot both become torsion
at a height-one prime. Thus every forbidden equality either has no
solutions or excludes at most one exponent when the others are fixed.
A large finite box avoids their union.

\begin{ordinaryinput}
Let $\mathcal A$ be the full lattice of bounded integral arrays of
expansion coefficients at the marked ordinary CM points, over
$\OO_{\mathbf C_p}$. Use the supremum norm on their masses.
The operators for both orientations of every good split prime
outside a fixed finite set and one
contraction $U$ act with norm at most one. A single integral family
$\E$ over $\La$ has eigenvalues $\tau(\Fr_l),L_*$ on evaluation.
Its boundary vanishes modulo $\ra$ and the ideal generated by its
individual CM masses meets $S_+$. At a cofinal family of finite-length
quotients $B$ of $A_*$ its scalar coordinates lift on evaluation to
classical cusp forms at the permitted levels, of total weights $j\ge4$.
Use any decomposition of $B$ into cyclic $O$-modules, lifting each
coordinate modulo its own power of $\varpi$.
On the classical spaces used for these lifts the operators intertwine
evaluation, the arrays are bounded, and the ordinary parts are jointly
semisimple.

The ordinary systems $x$ supply continuous representations
$\sigma_x:G\to{\rm GL}_3(O_x)$ over rings of integers in finite $p$-adic fields.
Their good eigenvalues are Frobenius traces, and their $U$-values
are products of the values $\ell_{x,w}$ of actual local sublines on
$h_w$. Opposite local quotient lines take the same values on
$h_w^-=(h_w^c)^{-1}$. No global stable line in any such system
equals all the specified sublines and lies in all the opposite kernels.
\end{ordinaryinput}

\begin{proposition}\label{prop:transfer}
Define $\Lambda_0=O_0[[\G]]$. Take the closure of pairs
$(H(x)_x,H_*)$ in $\prod_x O_x\times\Lambda_0$, where $H$ runs over
$O_0$-polynomials in the good operators and $U$, evaluated in the
classical systems and at their prescribed target eigenvalues.
Generate an ideal of $\La$ by $b$ with $(0,b)$ in this closure.
Let $\mathfrak c$ be its saturation by $S_+$ and the competing product
differences. Under the ordinary input
\[
                       (D')\ \subseteq\ \mathfrak c\ \subseteq\ \ra .
\]
If every nonvertical prime of
$P_\psi$ misses $S_+$, then \eqref{eq:aux} follows.
\end{proposition}
\begin{proof}
\textbf{One faithful line.}
Let $W$ be the sum of the evaluation images of just these classical
cuspidal spaces in the bounded $\mathbf C_p$-valued arrays. Put
$\mathcal I=\overline{\mathcal A\cap W}$. This is saturated by
division in $W$ before taking the closure. Each finite sum of images
is an equivariant quotient of the corresponding direct sum, since
the same array operators intertwine evaluation on every summand.
Its ordinary part is therefore jointly semisimple. The lifts and
saturation place $v=\E\bmod\ra$ in
$\mathcal I_{A_*}=\varprojlim_B(\mathcal I\otimes_O B)$.
The CM masses give $\ann_{A_*}v=0$ by saturation of
$\ra$ and faithful flatness of $O\to\OO_{\mathbf C_p}$.

The powers $U^{m!}$ converge strongly on $\mathcal I$ to a projector $e$.
Indeed this holds on the dense classical span by the slope decomposition,
and the powers are contractions. On each finite-length quotient $L_*^{m!}$
is eventually one, since the residue has finite order and the principal
units have bounded exponent. Thus $ev=v$. Let $T_0$ be the closure of the operator
polynomials over $O_0$ in $\prod_x O_x$, over all ordinary systems
in these spaces. Its action on $e\mathcal I$
is strongly continuous. On the dense ordinary classical span this
follows from joint semisimplicity, and the polynomials have norm at
most one. Strong continuity passes to the completed tensor above.
Thus
\[
        A_0\xrightarrow{a\mapsto av} (e\mathcal I)_{A_*}
                    \xleftarrow{H\mapsto Hv} T_0 .
\]
The first arrow is a homeomorphism onto its closed image by compactness
and faithfulness. The second lands in that image by density.
This gives a continuous substitution $T_0\to A_0$ and puts every
$b$ above in $\ra$. The extra differences are regular modulo $\ra$,
so $\mathfrak c\subseteq\ra$.

\step{The largest congruence.}
For the remainder of this proof redefine $A_0$ as the image of
$\La_0$ in $\La/\mathfrak c$, and take its total quotient ring $A$.
There is a continuous substitution $\xi:T_0\to A_0$ by definition.
Indeed the compact closed relation above maps to a graph since
all pairs with first entry zero have second entry zero in $A_0$.
All required differences and $S_+\cap\La_0$ remain regular by
saturation.
Both orientations and degree-one Chebotarev supply all $t(g)=(\tr\sigma_x(g))_x$ with target $\tau(g)$.
Adjoin determinants and take the closure again. Products are determinants
and six times each is a trace polynomial by Newton's identities,
so the graph remains single valued since $A_0$ has no $6$-torsion.

Take the compact local factor $T_0$ at the target residual point
by lifting idempotents in the cofinal finite quotients retaining
that point. Restrict the classical coordinates to its support. Put $L=(\prod_w\ell_{x,w})_x$.
Fix an order and let $h=\prod_w h_w$. Only on the diagonal target
do we use $\delta_3(h)=L_*$. There
\[
 s=\delta_3(h)-\delta_1(h),\qquad
 s\,\delta_3(g)=\tau(gh)-1-(\tau(h)-1-L_*)(\tau(g)-1).
\]
The element $s$ is regular by the competing product test. The
$\delta_3(g)$ span a dense $O_0$-submodule, so $sA_0\subseteq\xi(T_0)$.
Invert the inverse image of the regular elements of $A_0$. The resulting
ring $\T$ surjects onto $A$ since $x/u=sx/(su)$, and its kernel $I$
lies in the Jacobson radical since subtracting a kernel element from a
denominator preserves its eligibility.

\par\smallskip\noindent\textbf{One product recovers all roots.}
Adjoin the tuples $\ell_w=(\ell_{x,w})_x$ in classical coordinates
before the same localization. The resulting extension $\T'$ is finite
by the monic characteristic polynomials. In every residue field of
$\T'/I\T'$ the product condition selects precisely the third roots.
Thus both other linear factors are units there and hence in
$\T'/I\T'$ itself. The split cubic forces $\ell_w=\delta_3(h_w)$
in this entire quotient. Nakayama on $\T'/\T$ gives $\T'=\T$.
This retains nilpotents.

\par\smallskip\noindent\textbf{The matrix algebra.}
Write $\sigma=(\sigma_x)_x$. Its closed $T_0$-span is generated by
finitely many group matrices. Here is a proof valid in small characteristic.
On the common kernel of the residual characters every residual coordinate
is unipotent by its characteristic polynomial. Its image is therefore
pro-$p$ and has finitely many topological generators by the same Kummer
argument as before. Reduce the closed span modulo the closed product
with the maximal ideal. In the nonunital algebra generated by those
generators minus one, $(x+u y)^3=0$ identically in the indeterminate $u$.
Indeed the characteristic coefficients of group matrices are given by
trace, determinant and inverse trace. For sums, the cross terms of the
second coefficient and determinant are respectively
$\tr X\tr Y-\tr(XY)$ and
$\tr(\operatorname{adj}(X)Y+\operatorname{adj}(Y)X)$.
Thus the residual diagonal substitution computes all coefficients,
which vanish here, and Cayley--Hamilton applies. Now
$xyx=-x^2y-yx^2$ gives $x^2yx^2=0$. A word with four occurrences of one
letter vanishes by grouping them into two pairs. Inverses are polynomials.
This bounds word length. Add finitely many coset representatives, apply
Nakayama at each finite coordinate precision, and use compactness.
Denote the localized matrix algebra by $\B$. Each subsequent identity
can be tested in classical coordinates after clearing finitely many
denominators. If a numerator vanishes wherever their product is nonzero,
multiplying once by that product kills it everywhere.

\par\smallskip\noindent\textbf{The third column.}
For $k=h_w,h_w^-$ put $f_k(Z)=\det(Z-\sigma(k))$ and
\[
 P_k=f'_k(\ell_w)^{-1}
          \left.\frac{f_k(Z)}{Z-\ell_w}\right|_{Z=\sigma(k)}.
\]
The derivative is a unit. On one fixed pair let
$E=P_{h_{w_0}},\ Q=P_{h_{w_0}^-}$ and put
\[
 e_3=E,\quad
 e_1=\frac{(1-E)Q(1-E)}{\tr(Q(1-E))},\quad e_2=1-e_1-e_3 .
\]
The denominator maps to one. Coordinatewise rank-one identities give
orthogonal idempotents and $e_i\B e_i=\T e_i$. The diagonal substitution
on $\T[G]$ factors through $\B$ since its $i$th component is
$\tr(e_i\sigma(-))\bmod I$, by the explicit polynomial expressions
and the trace congruence. Write $\rr=\ker(\B\to A^3)$ and
$\B_{ij}=e_i\B e_j$. For $\{i,j\}=\{1,2\}$ put
\[
 M_i=e_i(\rr/\rr^2)E
       =\B_{i3}/(I\B_{i3}+\B_{ij}\B_{j3}),\qquad
 z_i(g)=\delta_3(g)^{-1}[e_i\sigma(g)E].
\]
Multiplication gives cocycles of characters $\chi_i=\delta_i/\delta_3$.
For local $g$, the additive matrix commutator with $\sigma(k)$ kills
$P_k$ on the right on the chosen side, and is killed on the left by
$P_k$ on the opposite side. It already lies in $\rr$. Taking the
$i3$ entry modulo $\rr^2$ thus gives
\[
         (\chi_i(k)-1)z_i(g)=(\chi_i(g)-1)z_i(k)
\]
for both $i$ on the chosen side and for $i=1$ opposite. The first
coefficient is a unit. This gives the strict primitives explicitly,
zero at $w_0$. The corresponding strict modules over $A$ surject
onto the $M_i$. For continuity take the $A_0$-span of the finitely
many generating block values and the local primitives. The block
map on the compact span is continuous into this lattice by its compact
presentation. Apply representability on finite lattice quotients,
then localize. The block values generate by construction.

The first character $\chi_1=\eps\Psi^\#/\Psi$ is the Tate dual
of $\Psi/\Psi^\#$, the character testing the positive divisors below. It varies only
over the positive subring and its cocycle is strict at all $p$-places. Specialize the positive
variable by the principal cyclotomic character times a sufficiently
deep finite cyclotomic character. The action is finite and nontrivial
at every $p$-inertia. Over its kernel field strict cocycles factor
through the finite class group, as away from $p$ local units have
finite abelian pro-$p$ image. Averaging and uniqueness of primitives
kill all solutions in characteristic zero. A nonzero positive
maximal minor therefore gives $M_1=0$. Nakayama now gives
$\B_{13}=\B_{12}\B_{23}$, whence $M_2=\B_{23}/I\B_{23}$ because
$\B_{21}\B_{12}\subset I e_2$.

An annihilator of $\B_{23}$ kills $(1-E)\B E$. If nonzero, clear
denominators for a finite generating set and retain also the nonvanishing
of $\tr(P_{h_w}E)$ and $\tr(P_{h_w^-}(1-E))$, which map to one.
At some retained classical coordinate the annihilator is nonzero.
The line $\im E$ there is globally stable. The two nonvanishings
force it to equal every indicated subline and lie in every opposite
kernel, contradicting the ordinary input. Thus $\B_{23}$ is faithful.
Since $\chi_2=\eps\Psi^{-1}$, the complementary presentation gives
\[
 (D')A\subseteq\operatorname{Fitt}_{0,A}M_2
   =\operatorname{Fitt}_{0,\T}(\B_{23})A
   \subseteq(\ann_{\T}\B_{23})A=0 .
\]
This puts the small-ring determinant in $\mathfrak c$. Cancel the common
Euler factors in $S_+^{-1}\La$ and use the stated prime condition
at the actual conductor to obtain \eqref{eq:aux}.
\end{proof}

\section{The ordinary Katz element and its positive divisors}\label{sec:katz}
\begingroup
\newcommand{\ko}{\mathfrak o}
\newcommand{\kr}{\mathfrak r}
\newcommand{\kb}{\mathfrak b}
\newcommand{\kd}{\mathfrak d}
\newcommand{\kc}{\mathfrak c}
\newcommand{\kS}{S_F}
\newcommand{\kG}{\mathcal G}
\newcommand{\kP}{\mathcal P}
\newcommand{\kl}{\widehat\lambda}
\newcommand{\ka}{\widehat\alpha}
\newcommand{\ke}{\mathbf e}
Put $C_0=\ker(\Gamma\to\Gamma^-)$, where $\Gamma^-$ is the anticyclotomic quotient.
Here $k$ denotes a weight, $\mathbf f=\overline{\mathbf F}_p$,
$\delta_0$ the finite label, $c$ complex conjugation and $\delta$ a CM parameter.
Write $\ko=\mathcal O_F$, $\kr=\mathcal O_M$, $\kb=\kd_F^{-1}$,
$T=\ko\otimes\mathbf Z_p$, $Y=\kb\otimes\mathbf Z_p$ and $U=T^\times$.
Use the ray group $\kG$ of modulus $\mathfrak C p^\infty$ with
$\operatorname{supp}\mathfrak C=S$, allowing arbitrary prime-to-$p$ modulus exponents.
Use geometric reciprocity, the comparison $\jmath:\C\simeq\overline{\Q}_p\hookrightarrow\C_p$
and CM embeddings inducing the selected places $w\in\Sigma$.
Read finite characters on either side via $\jmath$.
For class exponent $H$ take $k=Hu>12$ with $u$ sufficiently divisible.
Set $\alpha_f(\mathfrak a)=\prod_{\sigma\in\Sigma}\sigma(x)^{-u}$ for
$\mathfrak a^H=(x)$. This is well defined since the square of the type
norm of a unit is the type norm of its quotient by its conjugate.
For $\lambda=\alpha$ times any finite ray character put
$\kl(x)=\jmath(\lambda_f(x))N_p(x_\Sigma)^k$ using the product of local norms.
Thus $\lambda_\infty(z)=\prod_{\sigma\in\Sigma}z_\sigma^k$.
After powering, $\ka$ takes values in $1+4p\mathbf Z_p$ and factors
through $\Gamma$ since $\ka\ka^c=\epsilon^k$ and $\ka/\ka^c$ is
anticyclotomic. Choose $H,u$ simultaneously for norm pullbacks.

\step{Rows and integral frequencies.}
Let $\kS$ consist of the places under $S$ and the relatively ramified places.
By approximation choose $\delta^c=-\delta$, positive imaginary on $\Sigma$,
with $\kc_0\kr=(2\delta)\kb\mathfrak D_{M/F}^{-1}$ integral and
prime to $p\kS$. Indeed for a local integral basis $1,\vartheta$ the
difference $\vartheta-\vartheta^c$ generates the relative different.
Put $q_\delta(x\delta+y)=(x,y)$ and take
$q_\delta(\kr_v)\varsigma_v=\ko_v\oplus\kb_v$.
At $\kS$ use $\vartheta=(1,0)$ in the split case (a single omission
is second), a uniformizer in the ramified case and a lift of a
residue-field generator at inert places. Set
\[
 d_v=2\delta/(\vartheta-\vartheta^c),\quad
 (C,D)\varsigma_v^{-1}=q_\delta(C\vartheta+d_vD).
\]
At $p$ put $\kappa_v=2\delta_w$ and
$q_\delta(z)\varsigma_v=(-z_{\bar w},z_w/\kappa_v)$.
Thus $d_v,\kappa_v$ generate the respective absolute differents,
even at two. The determinant $c_*=\det\varsigma$ is one at $p\kS$.

Use the normalized Hilbert series
\[
 f_\lambda(\tau,g)=
 \frac{\Gamma(k)^d}{\sqrt{D_F}(-2\pi i)^{kd}}
 \sum_{(x:y)\in\mathbf P^1(F)}
 \frac{\prod_{v<\infty}\phi_v((x,y)g_v)}
      {\prod_\sigma(\sigma(x)\tau_\sigma+\sigma(y))^k},
 \qquad D_F=|\operatorname{disc} F|.
\]
Write $\lambda_+$ for restriction to the base ideles. Give the additive
unit ball and multiplicative unit group volume one. Pair $\ke_v$ with
the positive real exponential. For $v\mid p$ take
\[
 \phi_v(C,D)=\lambda_{\bar w}(-1)\lambda_+(C)^{-1}
       \int_{\ko_v^\times}\lambda_w(t)\ke_v(tD/C)\,dt
\]
extended by zero at $C=0$. At $\kS$, with $z=C\vartheta+d_vD$, use
\[
 \begin{array}{c|c}
 \text{split, second omitted}&\lambda_+(z_2)^{-1}\one_{\ko_v}(z_1/z_2)\\
 \text{split, both omitted}&\lambda_v(z)^{-1}\one_{v(z_1)=v(z_2)}\\
 \text{nonsplit, omitted}&\lambda_v(z)^{-1}\\
 \text{ramified, retained}&\lambda_v(z)^{-1}/(1-\lambda_v(\vartheta)).
 \end{array}
\]
Use zero off support. Elsewhere integrate
$\one_{\ko_v\oplus\kb_v}(rC,rD)\lambda_+(r)\,d^\times r$.
Homogeneity cancels the row scaling. After fixing content ideals
and balancing archimedean lengths by units, rows of size $\asymp X$
number $O(X^{2d})$, with bounded finite product and denominator
$\gg X^{kd}$ locally uniformly and on cusp strips of height bounded below.

Represent the quotient $\mathcal D$ of $\mathrm{Cl}_M$ by the image
of $\mathrm{Cl}_F$ and the classes of relatively ramified primes
using finite ideles $A$ trivial at $p\kS$.
Put $g_A=\rho_M(A)\varsigma$ using right multiplication in row coordinates,
$c_A=\det g_A=c_*\Nm_{M/F}A$ and $\kc=(c_A)$.
At $g_A^0=\operatorname{diag}(c_A,1)$ use the lattice
$\kc^{-1}\tau+\kb$, the frame $2\pi i\,dz$ and the second-row
multiplicative marking changed by $v_0\in U$.
The standard coefficient of $\kl(A)f_\lambda$ is zero except for
$\beta\gg0$, $\beta_p\in U$, when it is
\begin{equation}\label{eq:katz-table}
 \frac{\kl(A\,i_\Sigma(v_0\beta)i_{\bar\Sigma}(-v_0^{-1}))}
      {N_{F/\mathbf Q}\beta}
       \prod_{v\nmid p\infty}\jmath(B_{\beta,v})
       =\sum_j b_j\kl(x_j),\quad b_j\in O,\ x_j\in\kG .
\end{equation}
Here $i$ inserts local units. Changing $v_0$ multiplies every $x_j$
by the same idele $i_\Sigma(v_0)i_{\bar\Sigma}(v_0^{-1})$ relative to $1$. Indeed unfold the rows $(1,x)$
along the upper unipotent. The row at infinity vanishes at $p$.
Real residues give $\beta_\sigma^{k-1}(-2\pi i)^k/\Gamma(k)$
for positive frequency only. The quotient volume $\sqrt{D_F}$
and the prefactor leave the multiplier $\prod_{v<\infty}|\kd_F|_v$.
Thus $B_{\beta,v}=|\kd_F|_v\int\phi_v((1,x)g_A^0)\ke_v(-\beta x)\,dx$.
At $p$, $\ko_v^\perp=\kb_v$ gives
$\lambda_{\bar w}(-1)\lambda_w(\beta)\one_{\ko_v^\times}(\beta)$.
Right multiplication by $\operatorname{diag}(v_0,v_0^{-1})$
adds $\lambda_w(v_0)/\lambda_{\bar w}(v_0)$ and the differential
adds $N_p(v_0)^k$, giving the displayed avatar.
At good places integration in $x$ imposes $\beta/r\in\ko_v$ and gives
\[
 B_{\beta,v}=\lambda_+(c_A)^{-1}|c_A|_v
       \sum_{j=0}^{v(\beta c_A)}(q_v\lambda_+(\pi_v))^j,
\]
with empty sums zero. At $\kS$ replace $x$ by $x/d_v$.
On distant shells the bottom row is invariant under a fixed additive
ball on which the nonzero phase integrates to zero, uniformly for bounded
conductors and compact frequency sets away from zero. In the retained
case subtract one in the numerator before Laurent division.
For $Z=\lambda_v(\vartheta)$ the quotients at $v(x)>0,=0,-j<0$
are $Z^{-1},0,-\sum_{i=0}^{2j-1}Z^i$. All remaining finite sums
have integral volumes and phases at $p$. This proves the common table.

\step{From the cusp to the ordinary locus and back.}
Use \href{https://www.numdam.org/article/CM_1994__90_1_59_0.pdf\#page=7}
{Deligne--Pappas, 2.1--2.4} with polarization module $\kc$, full
level $D\ge3$ prime to $p$ and fixed pairing $\Tr(w_0(yx'-xy'))$
with $w_0\gg0$ generating $\kc$ at $pD$. There is one geometric
component per pairing. Indeed the determinant classifies oriented
rank-two projectives, and changes of level basis of determinant one
lift by elementary shears and approximation. Thus each pairing gives
one connected complex quotient. The pairing invariant of 2.13 is finite etale by trace duality.
It extends over the normal compactification by integrality, hence
identifies the finite etale Stein base of 2.4 by the complex comparison. The frames $g_A,g_A^0$ have equal determinant.

On the ordinary open both etale Tate lattices are free of rank one over $T$ by
local constancy from the elliptic tensors below. A marking
$\mu_{p^n}\otimes Y\hookrightarrow\mathcal X[p^n]$ is a basis of the dual
etale quotient by Cartier duality. Each component surjects by finite
etaleness. By \href{https://web.math.princeton.edu/~nmk/old/serretatelocmod.pdf\#page=11}
{Katz, Serre--Tate local moduli, Thm.~2.1}, deformations have
$T$-balanced pairing, symmetric under $w_0$ by rank one, so all
polarizations lift. Use the inverse pairing as coordinate in the
completion $O[[T]]$ of the additive lattice. At thickness killed by
$p^n$, $d\log$ gives a frame since $[p^n]^*=0$ on differentials.
Use $\det\omega\otimes(\det\ko)^{-1}$ so embedding determinants cancel.

Reindexing gives parallel weight $k$. On a fine complex component use
\href{https://doi.org/10.4310/jdg/1214430642}{Borel, Thm.~3.10}
to identify its algebraic structure with the
\href{https://annals.math.princeton.edu/1966/84-3/p11}{Baily--Borel}
open. For $d>1$ extend the dual line coherently across the finite
boundary, apply Hartogs to the values on generators and use GAGA.
For $d=1$ use boundedness at cusps.
The local functions are smooth on primitive rows. The generic section
descends to one marking since completions of a primitive row of fixed
pairing differ by shears by $Y$ at $p$, which fix the phase.
For a finite combination take one smooth level and clear a common
denominator $\vp^e$ on a finite affine cover of the ordinary
restriction. To test modulo $\vp^s$ afterwards deepen the marking so
that $p^n$ kills $O/\vp^{s+e}$. At all further depths the trivializations
are compatible. Each division by $\vp$ on an integral marked component
is unique one thickness lower by flatness.

Divisibility of all standard coefficients at all markings implies
divisibility on every ordinary completion. Conversely divisibility on
one marked completion implies, for each prescribed frequency,
divisibility at some standard marking. Fix a positive depth $n\ge1$
and the Hilbert tame level $D$. To see this, for
$b\in F_+^\times$ with $bT=Y$ restrict to
\[
 \tau=b(z+pt)/N_t,\quad N_t=1+t+pt^2,\qquad
 t\in\ko\cap Dp^n b\kc^{-1}\kd_F .
\]
In $E_z\otimes\kb$ replace the rows by $(bx/N_t,bptx/N_t+y)$
for $x\in\kc^{-1},y\in\kb$. This keeps the $p$-lattice and pulls the
polarization back to the trace form with multiplier $w_0 N_t/b$.
Only after choosing $b,t$ take a prime-to-$p$ elliptic width $D'$
clearing all tame lattice denominators, levels and degrees. There
is no congruence on $t$ modulo $D'$. Use the resulting prime-to-$p$
isogeny divided by the clearing integer. The polarization and inverse are integral since
vanishing on the corresponding etale torsion is checked generically.
On \href{https://web.math.princeton.edu/~nmk/old/padicinterp.pdf\#page=21}
{Katz's Tate curve} of parameter $q^{D'}$ the second row is unchanged.
Frequency $\beta$ gives degree $D'\Tr(b\beta/N_t)$ and phase
$\exp(2\pi i\Tr(bpt\beta/N_t))$. The lattice $D^{-1}\kc^{-1}$
follows from translations by $D\kc\kb$. Thus one may take $p\nmid D'$,
phases have order prime to $p$, and each degree has finitely many
terms. Compare after clearing denominators in the $\varpi$-adic
completion of $O[[q]][1/q]$, which preserves every reduction.

Modulo $\varpi$ the punctured Tate point is generic on the elliptic
moduli curve by its nonconstant $j$. All elliptic markings are absorbed
by the allowed Hilbert markings. At $z_0=(1+\sqrt{1-4p})/2$,
multiplication by $1+tz_0$ identifies the targets with the same marked
point since $t/b\in Dp^n\kc^{-1}\kd_F$. Use the actual multiplicative
summand there. This CM curve acquires good ordinary reduction since
$z_0$ has distinct roots $\zeta,\zeta'$ on the etale and multiplicative
lines. The etale and reverse dual multipliers are $b/(1+t\zeta)$
and $w_0(1+t\zeta')$. Thus the trace directions
$w_0 b(1+t\zeta')/(1+t\zeta)$ are dense in $w_0 b+p^nY$.
In coordinates centering this ball at $(1,0,\ldots,0)$, directions
$(1,p^{h_2},\ldots,p^{h_d})$ detect every nonzero germ. Indeed
$X_i\mapsto X^{p^{h_i}}$ and successively large $h_i$ isolate the least
exponent read last variable first. Each finite precision is locally
constant in the direction. This detects every integral marked component,
then every thickness by flat division. Conversely a zero completion
gives zero on its component by the same division. Set $t=0$ and vary
$b$ in a relatively compact positive box to isolate the desired
degree. Only finitely many collision hyperplanes occur and $bT=Y$
is open at $p$. Some marking of this Tate point lies on the component.

Thus finite combinations with all coefficients in $O$ give ordinary
expansions over $O$ even from $\mathbf C_p$ scalars. Indeed take the
finite-dimensional $O[1/p]$-span of the generic sections needed
before scalar extension, modulo the common coefficient kernel.
The coefficient functionals span a finite free lattice in its dual by the
provisional bound. A basis from them detects integral coordinates,
and the kernel vanishes on the ordinary tower by arbitrary division.

\step{Individual CM masses.}
Evaluate at $(\delta_\Sigma,g_A)$, with lattice $\mathfrak a^{-1}$
for $\mathfrak a=(A)$ and pairing
$\Tr_{M/\mathbf Q}(w_0 z^c z'/(2\delta))$.
CM points are algebraic and acquire good reduction
(\href{https://annals.math.princeton.edu/1968/88-3/p05}
{Serre--Tate, Thm.~6(a)}).
The split idempotents have dimensions equal to their heights on the
selected side and zero on the other, hence give a canonical lift with
\[
 \mathcal X_A[p^\infty]=(T[1/p]/T)\oplus V,\qquad
 V=Y\otimes\mu_{p^\infty},\qquad (u,y)\mapsto-u e_{\bar w}+\kappa_vy e_w
\]
in complex row coordinates. Use positive complex roots of unity.
The rational identity on the changed lattices is a prime-to-$p$
quasi-isogeny matching both bases and the periods
$\omega=\Omega_\infty dz=\Omega_p\omega(j)$ for a common algebraic
generator and the marking differential. Period products at $p$ use the
determinant of multiplication before passing to embedding coordinates.

Let $W_A(\kl)$ be the full expansion of $\kl(A)f_\lambda$ here,
regarded as a measure on $T$. By \eqref{eq:katz-table} and the two
implications, linear extension has norm at most one on $\ka$ times
locally constant functions, hence extends to $C(\kG,O)$.
To integrate a locally constant $\Phi$ against $W_A(\kl)$ simply insert
$\Phi(t)$ in the $p$-integrand. Indeed test
$\xi_b(u)=\ke_p(bu)$ for $b\in m^{-1}Y/Y$, $m=p^n$, writing $\ke_p=\prod_{v\mid p}\ke_v$.
For each $m$ extend scalars to a finite $O'/O$ containing the required
roots of unity, with thickness multiplied by $e(O'/O)$. Quotient by
\[
 \{(u/m,z):z\in V[m^2],\ z(v)^m=\xi_b(uv)\ (v\in T)\}.
\]
Over each $u$ this is a torsor under $V[m]$, hence the subgroup is
finite flat. The \href{https://stacks.math.columbia.edu/tag/07S5}
{quotient} $\phi$ specializes to $[m]$. Its generic kernel is
$m^{-1}(T\oplus Y)n(-b)/(T\oplus Y)$ by trace duality and the negative
finite phase, for the upper shear $n$. Thus the new frame is $g_A n(b)$,
with unchanged pairing and $\phi j=j_b[m]$. The polarization and
inverse extend by good reduction, agreeing on the special fiber by
cancellation of $m^2$ in the torsion-free homomorphism group. Transport tame level
by $\phi/m$. Both differentials pull back with multiplier $m$.
The new marking and tame level specialize to the old ones under
$\phi_0=[m]$. Hence one works in the same marked completion.
At each thickness for $e$ large,
$[p^e]\phi(u/(mp^e),1)=j_b(\xi_b(u\,\cdot)^{-1})$
by the defining relation, so Katz's lifting pairing gives inverse
parameter $\xi_b$. The shear inserts exactly this phase. Finite
Fourier inversion in characteristic zero proves the assertion.

Thus the measures are supported on $U$. For a projective row
$q_\delta(z)$ put $x=zA$. Its factors, apart from common constants,
are $\lambda_v(x)\phi_v(q_\delta(x)\varsigma_v)$.
At $p$ their local form is
\[
 \lambda_w(s)\int_{\ko_v^\times}\lambda_w(t)
        \ke_v(st/\kappa_v)\Phi_v(t)\,dt,\qquad s=-x_w/x_{\bar w}.
\]
Elsewhere they depend only on split valuation differences.
These differences give the exact sequence
\[
 1\to\mu(M)\to M^\times/F^\times\to
       \bigoplus_{v\ {\rm split}}\mathbf Z\to\mathcal D\to1 .
\]
Indeed the kernel corresponds under $z\mapsto z/z^c$ to norm-one units
by Hilbert 90, and the cokernel follows by ideal factorization.
Reindexing by the kernel proves invariance under $\mu(M)$ on $U$.
Put $I_M=[\kr^\times:\ko^\times]$, $z_M=I_M/p^{v_p(I_M)}$
and define
\[
        \kP(h)=z_M\sum_A W_A(h)(U/\mu(M))
\]
using a compact open fundamental domain. In characteristic zero
removing it costs $1/|\mu(M)|$, canceled by the number of rows for
each difference vector. The unit index is separate. The image of
$\kr^\times$ under $z/z^c$ lies between $\mu(M)^2$ and $\mu(M)$,
so at two $z_M=|\mu(M)|/|\mu_{2^\infty}(M)|$.

At a good split prime the central integral gives the sum of
$\lambda_1(\pi)^i\lambda_2(\pi)^j$ for $i,j\ge0$ with prescribed
difference. An omitted coordinate is fixed at exponent zero.
At nonsplit places the factors are directly the retained Euler
factor or one. At $p$ the sum over valuations is
\[
 \begin{aligned}
 Z_\kappa(0,\chi)
 &=\int_{F_v^\times}\chi(x)
 \int_{\ko_v^\times}\chi(t)\ke_v(xt/\kappa)\,dt\,d^\times x\\
 &=\begin{cases}
 (1-q^{-1}\chi(\pi)^{-1})/(1-\chi(\pi)),&n=0,\\
 q^{-n}\chi(\pi^{-n})\sum_{t\bmod\pi^n}^{\times}
 \chi(t)\ke_v(t/(\pi^n\kappa)),&n>0 ,
 \end{cases}
 \end{aligned}
\]
where $n$ denotes the local conductor exponent of $\chi$. Indeed for $n=0$ the transform is
$\one_\ko-q^{-1}\one_{\pi^{-1}\ko}$ locally, otherwise unit translations
and additive orthogonality leave only valuation $-n$.
Converting $2\pi i\,dz$ to the marking therefore gives
\begin{equation}\label{eq:katz-moment}
 \kP(\kl)=z_M\Omega_p^{k\Sigma}\jmath\left(
 \frac{(-1)^{kd}\Gamma(k)^d}{\sqrt{D_F}\Omega_\infty^{k\Sigma}}\,
 L_{\rm fin}^{(pS)}(0,\lambda)
 \prod_{v\mid p} Z_{\kappa_v}(0,\lambda_w)\right).
\end{equation}
These moments are nonzero by absolute convergence and primitive Gauss
sums. They determine the measure by finite inversion. The choice of
sufficiently divisible weight is immaterial. In \eqref{eq:katz-table}
the finite table works for any finite list of these weights and
twists, since $N_p(v_0\beta)^k$ has been absorbed into the avatar.
Clear one denominator and add the scalars in the common marked frame
at each thickness. The same Tate detection bounds the sum of their
expansions by the sup norm of the sum of the corresponding avatars
with the same coefficients. Those of any one weight span a dense
space, so the continuous extensions agree. For
$P_\psi^S$ evaluate at $\ka\gamma$ by taking $\lambda=\psi\alpha\gamma$.
This gives
\href{https://www.numdam.org/article/ASENS_1993_4_26_2_189_0.pdf\#page=42}
{Hida--Tilouine (5.6a)} at this weight with translated ideles,
$\kappa_v=2\delta_w$ also at $p$ as in
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v172-n1-p02-p.pdf\#page=95}{Hida, p.~134}, and $I_M$ replaced by $z_M$.
Rescaling $\delta$ by a totally positive $p$-unit $b$ translates
by $i_\Sigma(b)$, since the local factors gain $\lambda_w(b)$ and
the period contributes $N_p(b)^k$. With common choices, pushing
$[x]\mapsto\rho(x)[\delta_0(x)][a(x)]$ gives $P^S$ for every label.
Finite inversion after untwisting shows compatibility with quotients
and multiplication by $1-\Theta(\Fr_l)$ for each additional omission
$l$, without any division in the integral group ring.

\step{Separating the marked expansions.}
Write $N=\Gamma^-$, $\pi_-:\kG\to N$ and
$r=\pi_- i_\Sigma:U\to N$. Its image is open with kernel the full
local torsion $U_t$. Indeed modulo torsion the minus part of the
ray sequence is the difference of the two local unit lattices
since global units have torsion ratios. Write $U=U_t\times L$
and take $u\in U_t/\mu(M)$ by representatives. Twisting the rows
by finite characters of $N$ gives
\begin{equation}\label{eq:katz-shift}
  (\pi_-)_*(h\kP)=z_M\sum_{A,u}[\pi_-(A)]\,r_*(W_A(h)|_{uL}).
\end{equation}
Indeed the extra local factors are the twist on $x$ and at $p$ also
on $i_\Sigma(t)$, since diagonal ideles, nonsplit primes and local
torsion have trivial image. Use inversion and continuity.

On any coset $b_0r(L)$ pull back to $L$. The additive directions
are $a_i=(r|_L)^{-1}(\pi_-(A)/b_0)u^{-1}$.
No distinct ratio equals $B_\Sigma/B_{\bar\Sigma}$ for $B\in M^\times$.
Otherwise scale $B$ by $F^\times$ to be a $p$-unit. Then
$(A/A')B^{(p)}$ has trivial minus image, omitting $p$ from $B$.
A principal power of its ideal has generator with locally torsion
conjugate ratio, thus a global root of unity. The ideal is conjugation
invariant, forcing $A=A'$ in our representatives, then $u=u'$.

We show that a vanishing sum of the resulting restricted expansions
modulo $\varpi$ forces each term to vanish. First transport each
whole completed family by $[x]\mapsto[a_i x]$ and only then restrict
to its open support. In $D_0=\operatorname{Frac}\mathbf f[[T]]$ each
unrestricted function and family comes from a subfield $K_i$ finitely
generated over a finite field, of transcendence degree $d$. Indeed
the marked component has this dimension, its local ring injects
into its completion, and the data descend to finite constants.
Let $\rho_i$ denote the common Galois character on its two etale
lattices, identified by polarization. Their splitting fields $L_{i,n}$
modulo $m=p^n$ lie in $D_0$ by strict henselianity.
Over $L_{i,n}$ the torsor of lifts of an etale $m$-torsion point,
evaluated on the dual lattice, gives
\href{https://stacks.math.columbia.edu/tag/03PK}{Kummer classes}
$b_{i,x}$ indexed by $x\in T/mT$ by balancing. Their images in
$D_0^\times/D_0^{\times m}$ are $[a_i x]$ and Galois acts on $x$
by $\rho_i^2$ since both lattice entries transform by $\rho_i$. Indeed to correct a lift $P$ at level $p^e$,
$e\gg n$, to $m$-torsion after applying $p^{e-n}$ requires an
$m$th root of the inverse of $[p^e]P$, the inverse lifting pairing.
This holds on every truncation and hence in the complete local ring
by the power series criterion for $m$th powers.
Since
\[
 D_0=\bigoplus_{y\bmod mT}[y]D_0^m,\qquad
 [L_{i,n}:L_{i,n}^m]=m^d,
\]
these classes give a basis over the subfield of powers. Projection onto $y+mT$ is thus
defined inside $L_{i,n}$, with image in
$b_{i,a_i^{-1}y}L_{i,n}^m$. The projected equality lies in the
compositum of these splitting fields, finite Galois over the
compositum of the individual $K_i$.

Over the compositum of the $K_i$, at any one place $v\mid p$ the
ratios $\rho_{i,v}^2/\rho_{j,v}^2$ for $i\ne j$ have infinite image.
Otherwise,
after adjoining their splitting fields at level $4$ if $p=2$, level
$p$ otherwise, the unsquared characters agree since the resulting
principal units are torsion free. At closed points of a common
ordinary model, Frobenius $\pi$ over $\mathbf F_q$ satisfies
$\pi+q/\pi\in F$. Indeed the $F$-blocks on any prime-to-$p$
rational Tate module are two-dimensional of determinant $q$ by
the polarization and faithfulness, so this endomorphism is scalar
on each block and descends to $F$. Its $v$-value is determined by
the etale unit root. Thus all block traces agree, also for powers.
Such Frobenius powers are dense up to conjugacy. On a connected
finite Galois cover of a smooth affine model over the full constant
field choose $n$ such that
$\operatorname{Frob}^n$ acts on geometric components like a prescribed
$g$. Twist a component by $g^{-1}\operatorname{Frob}^n$ and use
\href{https://math.mit.edu/~poonen/papers/Qpoints.pdf\#page=236}
{Lang--Weil} over large extension degrees $1\bmod\operatorname{ord}(g)$.
By Brauer--Nesbitt and
\href{https://doi.org/10.2478/s11533-013-0370-1}{Zarhin, Thms.~1.2, 1.4}
there is a nonzero $F$-linear rational homomorphism over this finitely
generated field. It \href{https://www.kwlan.org/articles/cpt-PEL-type-thesis-revision.pdf\#page=220}
{extends over the completion} and stays nonzero by prime-to-$p$
torsion. On identifying special fibers it is some $B\in M^\times$,
as the two rank-one $p$-lattices bound the rational centralizer
dimension by $2d$ (an endomorphism killing $p^n$-torsion factors
through $[p^n]$). Katz's lifting criterion on both lattice inputs gives
$a_iB_\Sigma=a_jB_{\bar\Sigma}$, a contradiction.

Choose one Galois element separating all squares by avoiding finitely
many Haar-null subgroups. For $n$ large project the relation to each
unit coset $y+mT$. Conjugation inside the compositum of the splitting
fields puts the terms in distinct summands $[\rho_i^2 y]D_0^m$.
This proves separation without acting on $D_0$.
At fixed thickness replace $h$ by $\ka$ times a locally constant
lift and take a common marking depth. If any expansion survives,
divide the \emph{whole} sections on their marked components by
the common minimum power of $\varpi$, detected at the completions.
Apply separation only then to their restrictions. Root invariance
recovers the full unit support, contradicting the minimum.
Thus vanishing of the left side of
\eqref{eq:katz-shift} forces every $W_A(h)$ to vanish at that thickness.

\begin{lemma}\label{lem:fixed}
At the actual conductor of a finite $\psi$, every height-one divisor of
$P_\psi$ meeting $O[[C_0]]\setminus\{0\}$, $C_0=\ker(\Gamma\to N)$,
forces $\Psi=\Psi^\#$ there, where $\Psi=\psi[a]$ and
$\Psi^\#=\epsilon(\Psi^c)^{-1}$.
Such a divisor is nonvertical and simple.
\end{lemma}
\begin{proof}
Put $\chi=\Psi/\Psi^\#$. The prime extends from the positive ring
since $C_0$ is saturated. Suppose its $m$th power $J$ contains
$P_\psi$. Coact by
$[g]\mapsto[g][\bar g]$ in $\Lambda[[N]]$. Every mass in the
second variable remains in $J$. If a standard coefficient
$\sum b_j\Psi(x_j)$ survives, take the first maximal-ideal truncation
of $\Lambda/J$ detecting it. Its image lies in the socle. A cyclic summand projection
$\ell:\Lambda\to O/\varpi^s$ detects it at every
marking since changing marking multiplies it by a unit.
Lift $\ell(\Psi(x))$ by $\ka$ times a locally constant function.
Apply \eqref{eq:katz-shift} to this lift. The left side vanishes modulo
$\varpi^s$ by applying $\ell$ to the coaction. Separation and the
converse cusp test contradict detection.

Choose local nonzero frequencies at $\kS$ whose factors survive
modulo the prime. Indeed differences of bottom-row values belong
to the frequency ideal by finite Fourier inversion on differences
of equal small balls, whose transforms avoid zero. Split rows have
zero and unit regions. At a retained ramified place valuation $-1$
gives $q_v^{-1}Z^{-1}$. At a nonsplit omission constancy of
$\Psi_v(x+\vartheta)^{-1}$ forces triviality by comparing large $x,ax$
then writing elements as $a(x+\vartheta)$. This is impossible by
inertia in characteristic zero and infinite cyclotomic Frobenius
modulo $\varpi$.

Prescribe an idele $y$ by these frequencies and one elsewhere.
If $y/c_*$ has positive quadratic norm sign, write
$y=\beta c_*N_{M/F}A$ with $\beta\gg0$ by class field theory.
By approximation make $A$ close to one at $p\kS$ and reset those
components to one, preserving local factors and $\beta_p\in U$.
Use $A$ as class representative, allowed by \eqref{eq:katz-moment}.
This gives a surviving standard coefficient. Otherwise insert one
good inert uniformizer and repeat. For each $g\in G_M$ let its
geometric Frobenius tend to $cg$ in the abelian quotient by
Chebotarev. After removing unit prefactors the extra factor tends to
\[
 1+(\epsilon_F^{-1}(\Psi\circ\operatorname{Ver}_{F\to M}))(cg)
 =1-\Psi(g)/\Psi^\#(g).
\]
Closedness and cancellation put this difference in $J$, since powers
of a height-one prime in the power series ring are primary.
For a generator $\gamma$ of $C_0$ some $a(g)a(g^c)$ equals
$\gamma^e$, $e=1$ or $2$, since $(1+c)\Gamma\supset 2C_0$ additively.
The difference is nonzero modulo $\varpi$ and separable in
characteristic zero, proving both assertions.
\end{proof}
Thus $\bar P_\rho\ne0$. If just one side of a split pair away from
$p$ ramifies, its inertia excludes every such divisor.
\endgroup

\section{One Fourier kernel}\label{sec:kernel}

Assume $d\ge2$. We construct the family for the criterion using the
pullback method of
\href{https://www.math.ntu.edu.tw/~mlhsieh/research/IMCCM.pdf}{Hsieh, Sections 2 and 5}.
We give the sections and the normalizations here. The three local
calculations at $p$ will be operations on one function on a matrix
space. Fix a sufficiently divisible even weight $k>12$ as in the
rank-one construction. For finite $\gamma$ of $\G$ write
$\lambda=\psi\alpha\gamma$ with $\alpha$ the Hecke character of
type $k\Sigma$. On the complex side transport finite characters by
$\jmath^{-1}$. At finite places write $\mathbf e_v$ for the additive
characters paired with $\exp(2\pi i\Tr(\,\cdot\,))$ at infinity.
Local integral lattices have additive volume one and integral unit
groups multiplicative volume one.

\step{An integral hyperbolic plane.}
Put $R_p=\OO_F\otimes\Z_p$. Choose $\vartheta^c=-\vartheta$
positive imaginary in the chosen embeddings and a unit above $p$.
Write $t=(\vartheta_w)_{w\in\Sigma}$. Choose $a_0\in F$ with
$a_0\equiv t\bmod 2R_p$ integral at $p$ (zero for odd $p$).
Set $s=(a_0+\vartheta)/2$. Choose $\ell\gg0$ generating the
inverse different at $p$ with both $\ell$ and $\ell\vartheta$
in $\mathfrak d_F^{-1}\OO_M$, by approximation and clearing
denominators away from $p$. Put $m=\ell$.
Use row isometry groups $G_i=U(J_i)$, $gJ_i g^*=J_i$, where
$*$ is conjugate transpose, and $T=M^1$ on the line of form
$-\vartheta$. In the two spaces take
\[
 J_3=\begin{pmatrix}0&0&1\\0&\vartheta&0\\-1&0&0\end{pmatrix},
 \qquad J_4=\begin{pmatrix}0&I_2\\-I_2&0\end{pmatrix},\qquad
 (u,r,v,h)\Delta_s=(u,r-h,v,-sr+s^ch).
\]
On either hyperbolic pair $(y,x)$ write
$w_+=y-sx,\ w_-=-y+s^cx$. The basis change has determinant
$-\vartheta$, is integral invertible at $p$, and
$\Delta_s J_4\Delta_s^*=J_3\oplus(-\vartheta)$. Thus
$\iota_s(g,h)=\Delta_s^{-1}\diag(g,h)\Delta_s$.
At infinity use $Z_s=\left(\begin{smallmatrix}x&0\\y&s\end{smallmatrix}\right)$
with positive Hermitian imaginary part. The columns of
$\Delta_s\binom{Z_s}{I_2}$ are $(x,y,1,-y)^t$ and
$(0,0,0,-\vartheta)^t$, so the denominator determinant restricts
to $h(g_{31}x+g_{32}y+g_{33})$.

Let $Q$ stabilize the last two rows in $G_4$ and $P_3$ the last line
in $G_3$. Set
\[
 n_4(X)=\begin{pmatrix}1&X\\0&1\end{pmatrix},\quad
 m_4(A)=\diag(A,A^{-*}),\quad w_4=-J_4,\quad X=X^*,
\quad
 w_l=\begin{pmatrix}0&0&-1\\0&-1&0\\1&0&0\end{pmatrix},
\]
\[
 n_3(b,x)=\begin{pmatrix}1&-b^c/\vartheta&x-bb^c/(2\vartheta)\\
                  0&1&b\\0&0&1\end{pmatrix}.
\]
Put $Y_0=\diag(0,a_0/2), n_0=n_4(Y_0)$.
Subscript $0$ on the embedding and frame means $a_0=0$.
Thus $\Delta_s=\Delta_0 n_0^{-1}$,
$\iota_s=n_0\iota_0 n_0^{-1}$. At $p$ set
$\Upsilon_{s,w}=\Delta_{s,w}^{-1}$ in the chosen split factor,
with opposite side determined by isometry, and elsewhere set
$\Upsilon_s=1$.

\step{Finite sections.}
Under left $Q$ with lower right block $D$ the section transforms
by $\lambda_v(\det D)^{-1}$. Use a fixed bad set $S$ of $F$ away
from $p$, with inverse image $S'$ in $M$. Include all primes
away from $p$ under the conductor, above $2$, dividing a different,
or exceptional for the data, lattice or fine level. Reserve a further
split place $v_*$ in $S$ for a test below. A deep principal level at
a completely split rational prime suffices for neatness. Outside $pS$ take the unit
spherical section. At $v\in S$ use small compact open subgroups
$J_v$ of the $n_3$ and $V_v\subset T(F_v)$.
First fix the auxiliary Schwartz input and its one translation at
$v_*$ as in Section~\ref{sec:readings}. This uses no sections.
Then shrink $J_v$ inside its stabilizer, invariant under unit
dilations (take all Heisenberg coordinates in $\pi^N o$ for
$N\gg v(2)$), and take $V_v\subset\ker(\psi_v|_T)$, excluding
nonidentity global roots of unity at $v_*$.
Specify
\[
     \phi_{0,v}(\iota_0(w_l n,h))=1
             \quad(n\in J_v,\ h\in V_v)
\]
and extend by left equivariance and zero. Indeed the intersection
of $Q$ with the embedded product is the graph of $P_3$ acting on
the middle quotient. This follows by intersecting the standard plane
with the three-space and retaining the graph in the quotient.
Thus $(n,h)$ gives a chart at $(w_l,1)$, also at split primes.
The derivative is injective by the same stabilizer calculation and
the dimensions are four. The chart lies in the big cell $Qw_4 n_4(X)$
after shrinking, since the lower left block at the center
has determinant $2/\vartheta$. Shrink so the ratio to this determinant
is a unit killed by $\psi_v$. On $w_4n_4(X)$ the section is then a
fixed compact open indicator times $\lambda_v(2/\vartheta)$.
All twists other than $\psi$ are unramified away from $p$,
so compactness of the support gives a common compact open right
stabilizer $U_v$ of $\phi_{0,v}$ before the shear. Fix the tame level
inside all resulting stabilizers. At every finite $v\nmid p$ actually take
$\phi_{s,v}(g)=\phi_{0,v}(gn_0)$.

At $v\mid p$ use the chosen factor $\GL_4(K)$, $K=F_v$,
$o=\OO_K$, $q=\#(o/\pi)$, $d_v=\ell^{-1}$ and the conductor-zero
phase $e(x)=\mathbf e_v(x/d_v)$. Write $\chi_1=\lambda_w$,
$\chi_2=\lambda_{\bar w}$ and $\chi_+=\chi_1\chi_2$.
Take $I=1+\pi^r M_2(o)$ with
$r\ge\max(1,a(\chi_1),a(\chi_2))$. Use the positive Fourier transform
for $e(\tr(Y^t B))$. With
$\Phi(X)=\one_{M_2(o)}(X)\one_{o^\times}(X_{21})\chi_2(X_{21})^{-1}$
take
\[
 \phi_{s,v}(g)=
 \frac{\chi_2(\det g)}{\vol_{\GL_2} I}
 \int_{\GL_2(K)} (\Phi\otimes\wh{\one_I})((0,Z)g)
                              \chi_+(\det Z)\,d^\times Z .
\]
A character on restricted support is evaluated only there.
Changing $Z$ gives the induction law. The input is supported in
$\pi^{-r}M_{2,4}(o)$ and invariant by $\pi^r M_{2,4}(o)$,
so principal depth $2r$ in $\pi$ suffices.
At fixed $g$ the absolute integration is bounded by a constant times
$|\det Z|^{k-2}dZ$ on a compact set.

The Fourier transform of $\phi_{s,v}(w_4n_4(X))$ for
$e(-\tr(BX))$ is
\begin{equation}\label{eq:kernel}
                 \Phi(B)\chi_+(\det B)|\det B|^{-2},
\end{equation}
extended by zero at singular matrices. Integrating $X$ gives
$|\det Z|^{-2}\one_I((BZ^{-1})^t)$, so $Z\in I B$.
On this coset $\Phi(Z)=\Phi(B)$ and $\chi_+(\det Z)=\chi_+(\det B)$.
The absolute bound before inversion is now $|\det Z|^{k-4}dZ$
on a compact set. The transform is continuous and integrable, so
inversion and density determine the whole section independently
of $r$. This also proves invariance under integral upper block
shears, by translation of $X$. Right multiplication by
$\diag(H,u,h)$ for integral units, $H\in\GL_2(o)$ with
$H_{21}\in\pi^r o$, has multiplier
\[
       \chi_2(H_{22})\chi_1(u)^{-1}\chi_2(h)\chi_1(h)^{-1}.
\]
Indeed for $D=\diag(u,h)$ the new graph is $H^{-1}XD$, the left
factor is $\chi_2(\det D)/\chi_1(\det H)$, and in the Fourier integral
one replaces $B$ by $D^{-1}BH$. Its $21$ entry on the support is
$h^{-1}B_{21}H_{11}$ modulo $\pi^r$.

\step{Fourier expansion on the two sources.}
For good places write $T_v=\lambda_v(\pi_v)$ on the diagonal
$F_v^\times$, $\varepsilon_v=\tau_{M/F,v}(\pi_v)$, and put
\[
 \cN_k=
 \left(\frac{4\pi\Gamma(k)\Gamma(k-1)}{(2\pi)^{2k}}\right)^d
 \prod_{v\ {\rm good}}[(1-T_v)(1-\varepsilon_v q_v T_v)]^{-1}.
\]
For $\Im Z=(Z-Z^*)/(2i)>0$ take
\[
 \mathcal F_\gamma(Z,g_f)=\cN_k
       \sum_{\sigma\in Q(F)\backslash G_4(F)}
       \prod_{v<\infty}\phi_{s,v}(\sigma g_v)
       \prod_{\infty}\det(C_\sigma Z+D_\sigma)^{-k}.
\]
Here $(C_\sigma,D_\sigma)$ are the last two rows.
The principal idele relation gives well-definedness. A summand is
$O(H^{-k/2})$ locally uniformly, with $H$ the unnormalized $M$-height
of the exterior product of the last two rows. Indeed use the compact
local flag varieties, the definite kernel of projection at infinity,
and at a good place complete a primitive isotropic pair to an integral
Witt basis by correcting the duals by half their pairing.
There are $O(B^6)$ points of height $\le B$ even in $\mathbb P^5(M)$,
by ideal class representatives and unit reduction to a box of side
$O(B^{1/(2d)})$. Pl\"ucker coordinates distinguish the cosets. This
proves absolute convergence including uniformity on compact translates.

At the finite arguments used to test integrality, include $n_0$ on
the right away from $p$, then write $n_4(Y)m_4(A)$ modulo a section
stabilizer. Require this decomposition at bad places, use Iwasawa
at good places, and take $Y=0$, $A$ integral invertible at $p$.
A bad place kills all rational terms with singular lower left block.
The others have unique representatives $w_4 n_4(X)$, $X$ rational
Hermitian. Unfolding yields at a finite place, for frequency $\beta$,
\[
 \mathbf e_v(\tr(\beta Y))|\det A|_{M,v}^2
 \lambda_v(\det A)^{-1} W_{A^*\beta A,v},
\]
where $W_{\beta,v}$ is the negative Fourier transform in $X$ of the
big cell section. This is the substitution $X+Y=AX'A^*$.
At $p$ one uses \eqref{eq:kernel} with $B=d_v(A^*\beta A)_w$.
At bad places the transform is a finite sum over balls of volumes
prime to $p$, times the fixed character value above.
At infinity the transform is supported on $\beta>0$ and contributes
$\det(\beta)^{k-2}e^{2\pi i\tr(\beta Z)}$ after normalization.
Indeed the Laplace integral of $\det(B)^{k-2}$ on the positive cone
is $\pi\Gamma(k)\Gamma(k-1)\det(A)^{-k}$ for kernel
$\exp(-\tr(AB))$, by the Schur complement and one complex Gaussian.
Set $A=-2\pi i(X+Z)$ and use the determinant four of the real trace
pairing. The global probability normalization contributes
$2^d/(D_F\sqrt{|D_M|})$ from the lattice of $F^2\oplus M$.
A common open translation lattice and additive approximation identify
these coefficients with the classical expansion. Smooth Fourier
inversion at fixed imaginary part justifies restriction and regrouping.

\step{One quadratic form at all good places.}
Write $T=T_v,\varepsilon=\varepsilon_v$. For integral $\beta$
of nonzero determinant the answer is
\begin{equation}\label{eq:good-polynomial}
 \frac{W_{\beta,v}}{(1-T)(1-\varepsilon q T)}
   =\sum_{j=0}^{c(\beta)} (q^3T)^j
      \sum_{i=0}^{v(\det\beta)-2j}(\varepsilon q^2T)^i ,
\end{equation}
and for nonintegral $\beta$ the transform vanishes by translation.
Indeed the value on $X$ is $T^{b(X)}$ where $b$ is the lattice
index exponent of the graph $(I_2,X)$, the sum of positive pole
orders of its two elementary factors. Thus $b(X)\le n$ exactly
when $\pi^n X,\pi^n\det X$ are integral. The coefficient of $T^n$
in $W_{\beta,v}/(1-T)$ is the finite character sum over integral
$Y=\pi^n X\bmod\pi^n$ with $\det Y=0\bmod\pi^n$.
Insert additive orthogonality and group multipliers by conductor
$i=n-j$. Summing lifts forces $\pi^j\mid\beta$, hence
$j\le c(\beta)$, its content valuation, and contributes $q^{4j}$.
Complete the square by translating $Y$ by
$u^{-1}\operatorname{adj}(\pi^{-j}\beta)$ for a unit multiplier $u$.
The Gauss sum for $u(ab-N(z))$ modulo $\pi^i$ is
$(\varepsilon q^2)^i$. The first layer follows by counting the norm
fibers and the last digit forces the first to vanish every two layers.
Including the initial $q^{-n}$ leaves
\[
  \sum_{\substack{i+j=n\\ j\le c(\beta)}}q^{3j}(\varepsilon q)^i
              R_i(\pi^{-2j}\det\beta),\qquad
 R_i(x)=q^i\one_{\pi^i\mid x}-q^{i-1}\one_{\pi^{i-1}\mid x}
\]
with $R_0=1$, by summing over $u^{-1}$. This gives
\eqref{eq:good-polynomial}. At zero frequency the same count bounds
the ball volume by $q^{3n}/(1-q^{-1})$, justifying the absolute
local products since $|T|=q^{-k}$.

\step{Cancellation in each frequency.}
At $\diag(\tau_1,\tau_2)$ denote the restricted section by
$E^D_{\gamma,h}$, for a fixed opposite-line representative $h$
trivial above $p$ and the marked axes described below.
Let $A_v=(a_v,b_v)$ at $p$ and write
$H_0=\diag(h_1,h_2)$ for changes of the two source frames.
Use $b_v^t=\diag(z,-t)H_0,\ a_v^t=D_{\bar w}H_0$ with
$z$ the lower-rank marking unit and $D_{\bar w}\in\GL_2(o)$.
Put $B'=d_v b_v^t\beta_w a_v$, $m_\beta=N_{F/\Q}\det\beta$ and
$u^\circ=u|u|_p$. Each surviving term is a character value at a finite
idele $y$, starting with $(\det A_v)^{-1}$, multiplied at bad places
by the center determinant of the chart, and at good places by
the power of $\pi_v$ from the polynomial. At $p$ insert
$\det B'$ diagonally and $(B'_{21})^{-1}$ on the opposite side.
Hence $y_w=d_v^2\det b_v\det\beta$. In particular,
\[
 N_p(y_\Sigma)=N_p(\ell)^{-2}N_p(-tz h_1 h_2)m_\beta,\qquad
 \prod_{v\mid p}|\det B'|_v^{-2}=p^{4v_p(D_F)}|m_\beta|_p^{-2}.
\]

The ordered wedge of the $2\pi i\,dz_\sigma$ on a Tate source
contributes the embedding determinant of an integral basis to the
absolute differential, by evaluating on the multiplicative rows.
Together the two sources contribute $D_F^k N_p(h_1h_2)^k$.
For the functional $\beta_{k,k}$ using these two frames, each
elliptic coefficient of
$2^{-d}D_F^{k-2}N_p(-tz)^k\,\beta_{k,k}(E^D_{\gamma,h})$
is therefore a finite sum of terms
\begin{equation}\label{eq:two-table}
 \frac{c_{\rm away}(D_F N_p(\ell))^{2k}}
 {\jmath(\sqrt{|D_M|/D_F^2})(D_F^\circ)^4 (m_\beta^\circ)^2}
           \psi(y)(\wh\alpha\gamma)(a(y)).
\end{equation}
Indeed divide the finite character value by $N_p(y_\Sigma)^k$
to pass from the avatar to the smooth value, and use the archimedean
and covolume factors above. $c_{\rm away}$ collects the additive
phases, Jacobians, volumes and integral polynomial coefficients.
It is integral and independent of $\gamma$. The diagonal entries of
$\beta$ are in the inverse different at $p$, so the translation
phases in the elliptic tests have order prime to $p$.
At a fixed degree, positivity bounds both diagonal entries in each
embedding and then the off-diagonal entry. The frequency lattice
is fixed by the displayed supports. Thus only finitely many terms
occur. Both $D_FN_p(\ell)$ and $|D_M|/D_F^2$ are units at $p$.
In particular the factor $2^{-d}$ has already cancelled before any
integral comparison is made.

\step{The opposite line.}
Let $G_{\gamma,h}$ be the restriction at $Z_s$ with finite argument
$\iota_s(g,h)\Upsilon_s$. Set $K_T=\prod_{v\in S}V_v$ times full
torus units elsewhere. Exclude nontrivial global roots of unity at
$v_*$. Choose representatives $h_p=1$ in the finite quotient
$T(F)\backslash T(\A_{F,f})/K_T$ by weak approximation on $y/y^c$.
For $G_\lambda=\sum_h\lambda_f(h)G_{\gamma,h}$ one has
\begin{equation}\label{eq:lower}
 G_\lambda=\frac{\cN_k}{\prod_{v\in S}\vol V_v}
           E_{P_3}\bigl(\otimes_v f_v\bigr),\qquad
 f_v(g)=\int_{T(F_v)}
    \phi_{s,v}\bigl(\iota_s(g,h)\Upsilon_s\bigr)\lambda_v(h)\,dh .
\end{equation}
Here $E_{P_3}$ sums over $P_3(F)\backslash G_3(F)$ with real
factor $(g_{31}x+g_{32}y+g_{33})^{-k}$, and the finite
$f_v$ transform on the left by $\lambda_v(a)^{-1}$ if the last
row is scaled by $a$. The shear $n_0$ cancels by left equivariance
away from $p$ and at $p$ because
$\iota_s(g,h)\Upsilon_s=n_0\iota_0(g,h)\Upsilon_0$.
To see the identity, integrate over the opposite torus with volume
one at infinity. The real factor cancels its character and the
unit law following \eqref{eq:kernel} cancels it at $p$.
The stabilizer in $T(F)$ is trivial by our choice of $V_{v_*}$.
Each rational isotropic plane meets the three-space in a line $I$
by its Witt index. The remaining graph is an isometry parameter
in the one-space $I^\perp/I$, hence runs over $T(F)$ after choosing
a representative for the line. This unfolds the sum, with uniform
convergence on the compact torus quotient.

At bad places $f_v/\vol V_v$ is supported on $P_3 w_l J_v$
and equals one on $w_l J_v$ by the chart. At good places it is
spherical with value $L_v(0,\lambda)/L_v(0,\lambda_+)$ at one,
where $\lambda_+$ is restriction to the base ideles.
At an inert good place the torus is integral. At split places
write $h=(z,z^{-1})$. In the wedge norm for the two bottom rows of
$\iota_0(1,h)$ the growing factor on the two sides is
$\max(1,|z|)\max(1,|z|^{-1})$, up to bounded ratios unchanged
in kind by any fixed translation. This proves local absolute
integrability. At a good split place the coefficient of the varying
row must be in the intersection of the integer lattice and its
$h^{-1}$ translate, giving respectively $\lambda_w(\pi)^i$ and
$\lambda_{\bar w}(\pi)^{-i}$ for $i=v(z)\ge0$ and $i<0$ after
multiplication by the torus character. Summing gives the stated ratio,
and the Euler product is absolutely convergent.

\step{Restriction of the kernel at $p$.}
In the selected factor write $n(a,b,c)$ for the upper unipotent
with entries $12,23,13$ equal to $a,b,c$, respectively.
Set $w^\circ=-w_l$ and $F(a,b,c)=f_v(w^\circ n(a,b,c))$.
We claim
\begin{equation}\label{eq:three}
 F(a,b,c)=\chi_1(t)\!\int_{o^3}\!
       \frac{\chi_+(s)}{|s|^2}
       \frac{\chi_1(y-bx)}{|y-bx|}e(bs+ay-cx)\,ds\,dx\,dy .
\end{equation}
After the shear the last rows in the torus integral are
$(-1,-a,-c,0)$ and $(0,-1,-b,-h)/t$. Here $h$ denotes the first
component of the torus element.
The graph matrix is
$\left(\begin{smallmatrix}c-ab&-ah\\b&h\end{smallmatrix}\right)$.
Induction and the torus character supply
$\chi_2(-1)\chi_1(t)\chi_1(h)$. In the inverse of
\eqref{eq:kernel} put
\[
 B=\begin{pmatrix}-x&s-xd\\u&ud\end{pmatrix},\qquad
 x,s,d\in o,\quad u\in o^\times,\quad z=-uh .
\]
The Jacobian is one, $\det B=-us$, the phase is
$bs-cx+(a-d)(bx+z)$ and the character left after $\chi_1(t)$
is $\chi_+(s)\chi_1(z)$. Truncate $h$ first in annuli.
Integrating $d$ forces $y=bx+z\in o$, bounding $z$.
Near zero there is absolute convergence. The additive volume of the
$u$-units cancels the denominator in $d^\times z$.
This proves \eqref{eq:three} in all residue characteristics.

\section{The ordinary lattice and its cuspidal kernel}\label{sec:ord-geometry}
\begingroup
\newcommand{\ordLan}[2]{\href{https://www.kwlan.org/articles/cpt-ram-ord.pdf\#page=#1}{#2}}
\newcommand{\ordV}{\mathcal V}
\newcommand{\ordI}{\mathcal I}
\newcommand{\ordD}{\mathfrak d}
\newcommand{\ordX}{\mathfrak X}
\newcommand{\ordU}{\mathfrak U}
\newcommand{\ordY}{\mathfrak Y}
\newcommand{\ordZ}{\mathfrak Z}
\newcommand{\ordJ}{\mathfrak J}
Write $R=R_p=\OO_F\otimes\Z_p$, $R^\vee=\ordD_{F,p}^{-1}=\ell R$,
$t=(\vartheta_w)_{w\in\Sigma}\in R^\times$, $s=(a_0+\vartheta)/2$,
with $a_0=0$ for odd $p$, $a_0\equiv t\bmod 2R$ at two.
Keep $m=\ell$ and the single sufficiently divisible even $k>12$.
Put $O_r=O/\vp^r$, $K=O[1/p]$. Enlarge $O$ once for the fixed
CM models and geometric components. Write $L$ for
\ordLan{34}{Lan, \emph{Compactifications of PEL-Type Shimura Varieties
and Kuga Families with Ordinary Loci}}, with the
\href{https://www.kwlan.org/articles/cpt-ram-ord-err.pdf}{corrected cone refinements}.

\step{One tower for both differentials.}
Use the common rational similitude group on $\OO_M^3$ for
$-2\pi i\Tr_{M/\Q}(\ell vJ_3\bar w^{\,t})$ and the fixed neat tame
level. Rows transform by $v\mapsto vg^{-1}$ as in
\href{https://www.kwlan.org/articles/cpt-ana-alg.pdf\#page=11}{Lan, (2.3.1)}. The lattice
is integral since $\ell,\ell\vartheta\in\ordD_F^{-1}\OO_M$.
At $x_*=(s,0)$ the rows
$w_+=y_1-sx_1,\ w_-=-y_1+s^cx_1$ diagonalize the plane with
entries $\vartheta,-\vartheta$ and determinant $-\vartheta$.
This splitting is integral at $p$, including at two.
Together with the middle row $w_2$ it gives the two positive lines
and one negative line. The complex structure acts by $-i,i$ on
the respective blocks at the selected embeddings and by their
conjugates opposite. The Riemann form is positive since
$\ell\gg0$ and $\Im\vartheta_\sigma>0$.

At $p$ the two factors of $R\oplus R$ are paired perfectly
by trace duality. Use the multiplicative lattice
$D^0=(Rx_1,Rx_1+Rw_2)$ with its opposite isotropic complement
$(Ry_1+Rw_2,Ry_1)$. The Lie multiplicities are $(1,2)$ throughout
each pair of local fields. The reflex traces are therefore sums
of local traces with these multiplicities and the reflex completion
is $\Q_p$. The dual of the graded quotient with conjugate action has
the same multiplicities. This verifies \ordLan{209}{$L$, Assumption
3.2.2.10} in characteristic zero for this type A datum. The two
idempotents split the Hodge bundle integrally.

Use $U_{p,1}(p^a)$ of \ordLan{209}{$L$, Defs.~3.2.2.8--9},
the kernel on the flag stabilizer modulo $p^a$ of
$b\mapsto\nu(b)^{-1}b|_{D^0}$ by duality, with $\nu$ the lattice multiplier.
The level at $a=0$ is the full integral group. Use zero only for the base and its components.
On isometries, for $a>0$,
\[
 K_a=\{g\in\GL_3(R):g\bmod p^a\in U(R/p^a R)\},\qquad
 U(b,c)=1+bE_{23}+cE_{13}.
\]
In the level triple of \ordLan{217}{$L$, Defs.~3.3.3.1--4}
the dual marking is forced by polarization and the retained marking is
$j_0a_{\rm mult}^{-1}$ by \ordLan{235}{(3.3.5.4)}.
All basis changes lift by the integral Levi, all unit multipliers by scaling
$D^0$ alone. Compatible markings can be completed to frames by lifting
dual quotient bases. On the special fibre the multiplicative subgroup
is unique. After identifying the dual by polarization, the character
lattice in \ordLan{245}{$L$, Thm.~3.4.1.9} is
\[
 ((R^2\oplus R)^{\otimes_{\Z_p}2})_{\rm balanced,sym}
 \simeq R^2,\qquad (x,x')\otimes(y,y')\longmapsto xy'+yx'.
\]
The two idempotents kill same-side tensors and the inverse uses just
one order of the mixed tensors. Thus $r_D=r_\nu=r_H=0$.
By \ordLan{247}{$L$, Thm.~3.4.2.5} and
\ordLan{255}{Cor.~3.4.4.3}, the marked ordinary interiors $\ordU_a$
have completed local rings $O[[R^2]]$ and the forgetful maps on
each thickness are finite \'etale. Here and below $R^2$ is additive.

Keep the isometry components in characteristic zero and, in the ordinary
special fibre at depth zero, the components meeting the reductions of
$(x_*,g)$ for $g=(g^p,1)$, with arbitrary tame isometry representative.
Take their full ordinary inverse images. Indeed the CM lines acquire
good reduction by \href{https://wstein.org/papers/bib/Serre-Tate-Good_Reduction_of_Abelian_Varieties.pdf\#page=10}{Serre--Tate, Thm.~6}.
Each local summand has dimension zero or its full height, so the
positive lines are \'etale and the negative one multiplicative on
the selected side. Tame lattice changes use prime-to-$p$ isogenies.
Over these points the lifts form a full
$\ordJ_a=\operatorname{Aut}_{R\oplus R}(D^0/p^a D^0)$-torsor, hence so
does the whole cover by finite \'etaleness. Every marked component
meets one of these points since each covers its connected base.
Denote all their compatible markings by $\ordX$.

\begin{lemma}\label{lem:ord-detect}
In the scalar lattice
$\ordV=\varprojlim_r\varinjlim_a H^0(\ordU_a\otimes O_r,\OO)$
the maps to the masses of the completed expansions at $\ordX$ are
jointly isometric. Consequently for an $\ordV$-valued measure on
$\G$, every integral linear reading belongs in $\La$ to the ideal
of its individual CM masses.
\end{lemma}
\begin{proof}
For $p^a O_r=0$ the marking gives all invariant differentials by
$d\log$. On the special fibre a zero germ on an integral component
forces vanishing there. Flatness gives division by $\vp$ with one
less thickness, also in the direct limit. Thus $\ordV$ is complete
and torsion free, and its embedding in the product of copies of $O$
is saturated. The expansions use the completed group algebra of the formal
torus, so the coordinates are precisely the masses on compact opens.
For the ideal $I$ of these coordinates of the measure, tensor the
embedding with $B=\La/(I+\m_\La^r)$. Reduce the measure as
$\sum_x\mu(xV)\otimes[x]$ over cosets of any open subgroup $V$
mapping to one in $B$. This preserves injectivity by
saturation over the DVR, and commutes with the product by finite
presentation over $O$. All coordinates vanish there. Apply the reading
and use Krull intersection.
\end{proof}

\step{Restriction and descent.}
Write $\beta_k^-$ for evaluation in the selected absolute determinant,
$\beta_j$ for the total determinant, and $\beta_{k,k}$ for both
Hilbert absolute determinants. Apply the preceding
\href{https://www.numdam.org/item/CM_1994__90_1_59_0.pdf\#page=8}{Deligne--Pappas}
argument to $\OO_F\tau+\OO_F$, polarization module $\ordD_F^{-1}$,
tame full level $D'$ with fixed pairing and markings $\mu_{p^a}\otimes R$.
The unmarked ordinary special fibre is geometrically integral and
the marked components cover it. For each auxiliary level use a
positive local generator $w$ of $R^\vee$ at $p$ also generating the
polarization module at primes dividing that level. Replacing $w$
by $\ell$ multiplies the second input of the balanced pairing by
$\ell/w\in R^\times$ without changing the marking differential.

One elliptic parameter suffices for both sources. Fix the Hilbert
level $D'$ and a positive depth $a\ge1$. In each slot independently
put $v\in D'p^a\OO_F$, $N_v=1+v+pv^2$ and
$\tau_v(z)=(z+pv)/N_v$. Relative to $E_z\otimes\OO_F$ this changes
the lattice to the rows $(x/N_v,pvx/N_v+y)$, unchanged at $p$.
After fixing both slopes choose a common prime-to-$p$ elliptic width
clearing the tame lattice denominators, levels and both degrees.
It need not divide either slope parameter. For
$lL_0\subset L'\subset l^{-1}L_0$, $p\nmid l$, quotient by
$l^{-1}L'/L_0$ and divide the isogeny by $l$. The prescribed pairing
and its inverse descend since vanishing on the relevant prime-to-$p$
torsion can be checked in characteristic zero. The same construction
applies to all tame lattice changes below after deepening the
auxiliary source level.

As in the rank-one test the punctured Tate point is generic, and
changes of elliptic marking are absorbed independently in both slots.
At $z_0=(1+\sqrt{1-4p})/2$, multiplication by $1+vz_0$ identifies
the intersections with the same marked point. Use the actual
multiplicative idempotent, as $z_0$ has distinct roots $\zeta,\zeta'$
on the \'etale and multiplicative parts at $p$. In the ordinary
pairing of \href{https://web.math.princeton.edu/~nmk/old/serretatelocmod.pdf\#page=11}{Katz, Thm.~2.1}
the character lattice of each source is $R$ by balancing
and symmetry in rank one. The direction is
$w(1+v\zeta')/(1+v\zeta)$ for a generator $w$ of $R^\vee$. The pulled-back trace multiplier $wN_v$ is divided by
$(1+v\zeta)^2$. Thus joint directions are dense in an open ball
about a primitive vector. In coordinates with centre $(1,0,\ldots,0)$
the same lowest-term test works in $2d$ variables, using
$X_i\mapsto X^{p^{m_i}}$ with $m_1=0$ and successively large $m_i$.
Only a finite approximation is needed. Every product component
contains an intersection, giving detection also at every thickness
by flat division.

Use the lower map $i_{g',z,P}$ from the first source given by
$A\otimes_{\OO_F}\OO_M$ plus the fixed positive line, with the
tame lattice $g'$ and multiplicative row changes
$(z,P)\in R^\times\times\GL_2(R)$. The tensor pairing is
$\lambda_\ell\Tr_{M/F}(u\bar v)$, giving cross coefficient one on
opposite idempotents. The map lands on the chosen components since
its value at $\tau=s$ is a specified CM point. Evaluate the second
source at $A_s$. Its lattice at $p$ is maximal since
$s_\Sigma-s_{\bar\Sigma}=t$ is a unit. Take its marking $j_*$ from the row
$(1/t,-s_{\bar\Sigma}/t)$, and write
\[
 \omega_{\rm alg}=a_\infty\omega_s=a_p\omega(j_*),\qquad
 P_*=\jmath(a_\infty)/a_p,\qquad C_*=N_p(-t)^kP_*^{-k},
 \qquad c_k=2^{-d}D_F^{k-2}.
\]
Here $\omega_s$ is the ordered wedge of $2\pi i\,dz_\sigma$ and the
algebraic differential is transported by the rational identity.
With $C=\diag(1,t)$, right translation by $\diag(H,u)$ gives
$z=u^{-1},\ P=CH^tC^{-1}$ by inverse action on rows.
In \eqref{eq:two-table} use $D_w=\diag(z,-t)$,
$D_{\bar w}=C^{-1}PC$. Indeed the row of $j_*$ is
$(-t^{-1}w_-,t^{-1}w_+)$ at the two places, whereas the last row on
the second plane under $\Upsilon_s^{-1}$ is $(w_-,t^{-1}w_+)$.
More explicitly the finite argument of $E^D_{\gamma,h}$
also depends on $g',z,P$. Away from $p$ use $\iota_s(g'^p,h^p)$
without another shear. At $p$ take $m_4(A)$ with
$b_v^t=D_w,\ a_v^t=D_{\bar w}=H^t$.
Complete the second CM row by the inverse frame
$\left(\begin{smallmatrix}0&-t\\1/t&-s_{\bar w}/t\end{smallmatrix}\right)$
of determinant one, on the second axis. After this specialization
the two inverse frames, here and for
$\iota_s(\diag(H,u),1)\Upsilon_s$, have the same bottom rows
$(zx_1,w_-)$ and $H^t(x_1,t^{-1}w_+)^t$ on the two sides.
Consequently their ratio fixes both bottom rows, hence is an integral
upper block shear by the isometry condition. This is precisely the
right invariance proved after \eqref{eq:kernel}.
At the two Tate points changes $h_1,h_2$ multiply both source
matrices on the right by $\diag(h_1,h_2)$.
Evaluation at $j_*$ contributes $P_*^{-k}$ and changing the first
marking contributes $N_p(z)^k$ since its new differential has multiplier
$N_p(z)^{-1}$. Hence the preceding complex
restriction gives, with $e_*$ evaluation on the second source,
\begin{equation}\label{eq:ord-double}
 i_{g',z,P}^*\big(c_k C_* \beta_k^-(G_{\gamma,h})\big)
 = (1\otimes e_*)\big(c_k N_p(-tz)^k\beta_{k,k}(E^D_{\gamma,h})\big).
\end{equation}
We read algebraic sections via $\jmath$ throughout.

For fixed $h$, the admissible maps in \eqref{eq:ord-double} detect
the integral lattice. At $(x_*,g)$ take $g'=(b^p g^p,1)$ with
$b$ a rational isometry of the two positive lines together,
$b_p\equiv1\bmod p^a$. The planes projecting isomorphically to
both blocks form a dense open
of the isotropic Grassmannian, the orbit of the reference graph
under this positive group. Hence each prescribed open translate
meets it, giving $\iota_s(g'_v,h_v)\in Q(F_v)n_0U_v n_0^{-1}$
at each bad place. Cayley coordinates give simultaneous weak approximation,
also with any smaller open condition at $p$. Row multiplication
by $b$ identifies the intersections, including the marking modulo
$p^a$. On the \'etale lattice $R^2\oplus R$ the first tensor source
varies the first positive line against the negative line.
Thus the character map to its rank-one torus is projection onto the
first coordinate up to units, precomposed by $b_p^{-1}$ on the
positive block. Indeed the two idempotent rows
$(1/t,-s_{\bar\Sigma}/t),(-1/t,s_\Sigma/t)$ give the two opposite
pure lines with unit multipliers. Composing with $\Tr(\ell\,\cdot)$
therefore gives a dense set in a primitive open ball of $(R^\vee)^2$.
The preceding lowest-term test applies at each fixed target depth,
before choosing the auxiliary source levels.

\begin{lemma}\label{lem:ord-family}
There is one bounded $\ordV$-valued distribution satisfying
\begin{equation}\label{eq:ord-family}
   \E(\wh\alpha\gamma)=c_k C_*\,\beta_k^-(G_\lambda),
          \qquad \lambda=\psi\alpha\gamma
\end{equation}
for every finite $\gamma$ of $\G$. On the original marked axis
$x_\sigma=D\sigma(b)z_0',\ y=0$, with $b\gg0$ a unit at $p$ and
$D$ a sufficiently divisible prime-to-$p$ width, let $r_\beta$
read degree $D\Tr(b\beta)$ when this isolates the central index
$\beta$, including $\beta=0$. For $A_{\beta,g,H,u}$ the central
coefficient of $G_\lambda$ at transverse coordinate zero and finite
representative $(g^p,\diag(H,u))$,
\begin{equation}\label{eq:ord-axis}
 r_\beta\E(\wh\alpha\gamma)=
     2^{-d}D_F^{3k/2-2}C_* N_p(z)^k\jmath(A_{\beta,g,H,u}).
\end{equation}
\end{lemma}
\begin{proof}
Holomorphic sections on these characteristic-zero interiors are
algebraic. Extend the bundle coherently to the normal projective
minimal compactification and take its double dual. Across the
boundary of codimension at least two analytic sections extend by
Hartogs (locally use a presentation of the dual), then apply GAGA.
For a finite list of twists take their common $r$ at each $v\mid p$ in
\eqref{eq:kernel}, then level $p^a$ with $a v(p)\ge2r$.
The principal congruence part fixes the kernel, as do integral
upper shears. On the lower space the unipotents act by
$\diag(n_3,1)$ after the prescribed change of basis, so $K_a$
suffices. On each fixed space first clear a common denominator
on the ordinary interior by a finite affine cover, then deepen
the marking for the resulting thickness as in the rank-one test. All coefficient tests above also
descend scalars. In any finite-dimensional $K$-span of evaluation
images the integral lattice is full and finite, since finitely many
tests already separate over $K$. Modulo $\vp$ the tests span its
dual by detection, so some are an integral dual basis. Their values
in $O$ suffice even on a vector with $\C_p$ coefficients.

For $f=\sum_\gamma b_\gamma\wh\alpha\gamma$ with values in $O$,
the paired table \eqref{eq:two-table} before $e_*$ replaces each $(\wh\alpha\gamma)(a(y))$ by $f(a(y))$.
It is integral. The two tests and $e_*$ give integrality for each $h$ and
vanishing when $f=0$. Multiply by $\psi(h)$ and translate $f$ by
$a(h)$ before summing in $h$, since $h_p=1$. These inputs are dense in $C(\G,O)$
by finite Fourier inversion in characteristic zero and multiplication
by the unit-valued $\wh\alpha$. This proves \eqref{eq:ord-family},
also after any finite scalar extension.

At a rational cusp the centre has a full translation lattice. The
coefficient $A_\beta(y)$ is entire by integration over its real torus
at any sufficiently large height. Comparing transverse translations
gives periodicity on a full lattice of
\[
 |A_\beta(y)|\exp\bigg(-2\pi\sum_\sigma
              \sigma(\beta)|y_\sigma|^2/(2\Im\vartheta_\sigma)\bigg).
\]
Indeed both differential factors are one for the unipotent translations
and the height changes by the difference of the two quadratic terms.
Liouville in one variable excludes a negative embedding and makes
$A_0$ constant. Thus only $\beta\gg0$ and zero remain. On the
marked axes the indices lie in one fractional lattice, contained at
$p$ in $R^\vee$, since $\diag(H,u)$ normalizes the integral radical
in $K_a$. Near $b=1$ only finitely many positive indices can
compete at a given trace, so avoid their proper hyperplanes to
isolate $\beta$ independently of $\gamma$.

Take $\operatorname{Tate}(q^D)\otimes_\Z\OO_M$ plus the fixed line
and change the tame lattice as above, including the slope $b$ in
the first row. The second row is unchanged. The punctured ring
$O[[q]][1/q]$ suffices since all tame torsion needed is supplied by
the width and the multiplicative markings use only $\mu_{p^a}$.
Compatible markings give the punctured map to the ordinary branch.
Indeed the generic lift extends through finite normalization by
integral closedness. The Tate differential is $d\log$ by
\href{https://web.math.princeton.edu/~nmk/old/padicinterp.pdf\#page=21}{Katz, \S2.2}.
On this first source the selected wedge contributes
$\det(\sigma(e_i))^k=D_F^{k/2}$ for an integral basis of $\OO_F$.
There is no slope derivative. This gives \eqref{eq:ord-axis}
coefficientwise on the algebraic elliptic curve in characteristic
zero, then at every thickness by clearing denominators. The
representative here is $g$, independently of the $g'$ used in
detection.
\end{proof}

\step{The boundary and the cusp ideal.}
Let $Y_a$ be the full integral minimal model,
$\ordY_a$ its partial ordinary open, and $\ordZ_a$ the boundary
in this open. On thickenings retain the components specified above.
By \ordLan{418}{$L$, Thm.~6.2.1.1(1),(2),(4),(6)} and
\ordLan{423}{Prop.~6.2.1.6(1),(3),(4)}, $\ordY_a$ is flat with
geometrically normal fibres (the neatness clause of (6.2.1.9)).
The only proper strata have isotropic rank one. They are closed,
and their residual definite line has zero deformation lattice by
the same balanced tensor computation. Hence the boundary is
finite \'etale at every thickness, of codimension $2d$.
It is the restriction of the flat closure of the generic boundary
since flat closed quotients are determined by their generic fibres.

Use the actual total Hodge determinant $\omega$ on $Y_a$.
The auxiliary Siegel construction takes $(a_1,a_2)=(1,0)$ since the
polarization degree is prime to $p$. Thus all exponents are one in
\ordLan{158}{$L$, Lemma 2.1.1.1}, \ordLan{173}{Lemma 2.1.2.35}
and \ordLan{178}{Prop.~2.2.1.2} with neat auxiliary level. The line is ample and
its Hasse section modulo $p$ has weight $p-1$ and value one in
the marked frame by Verschiebung. By
\ordLan{440}{$L$, 6.3.1.6--8, Prop.~6.3.2.2 and Cor.~6.3.2.5},
on every thickness $\ordY_a$ is affine and open and closed in the
Hasse open. We do not require equality with that open.

Every special cusp at level zero lifts uniquely on its \'etale
stratum. Its generic point is represented by a rational isotropic
line and a finite isometry, by
\href{https://www.kwlan.org/articles/cpt-ana-alg.pdf\#page=51}{Lan's comparison, Thm.~5.1.1}
at principal level followed by projection. Indeed the generic
isometry components remain open and closed on the normal ordinary
model by extension of idempotents. Witt extension puts the line
in standard position. Integral bases adapted to flags give Iwasawa
decomposition at $p$. Approximation in the rational parabolic
(use $v/v^c$ on its norm-one factor) puts the finite representative
in the form $(g^p,1)$. Thus the complex limit is that of the
preceding axis with $b=1$.

Put $B_q=O[[q]]$.
In the Tate frame, high projective coordinates of $Y_0$ belong to
$B_q[1/q]\cap K[[q]]=B_q$. The first inclusion comes from the
punctured family, the second from positivity above. Work first over a number field
on the elliptic curve, taking a differential on the fixed line
reducing to its marked frame, then extend scalars.
Their reductions have no common zero at the origin since a high
Hasse power lies in their span modulo $\vp$ by Serre vanishing,
and evaluates to one. Thus the axis extends. At deeper levels its
marked lifts extend by normality of $B_q$ and finiteness of the
full forgetful maps (\ordLan{185}{$L$, Prop.~2.2.3.1}).
The special puncture is ordinary, hence so is the origin by
open-closedness in the Hasse open. Its value at $q=0$ lies in
the flat boundary by the generic comparison. The marked lifts
hit every point over the cusp. Indeed the formal forgetful map is finite
by \ordLan{433}{$L$, Cor.~6.2.2.7}. On the normal special fibre
the invariants under $\ordJ_a$ are the base ring by descent on
the dense interior and integral closedness. Two distinct orbits
could be separated by a function zero on one and one on the other.
The product of its translates contradicts descent. Compactness
allows one compatible marking for every compatible sequence.

\begin{lemma}\label{lem:ord-cusp}
The kernel of the marked constant terms on $\ordV$ is the closure
of integral classical cusp evaluations of total weights $j\ge4$
at the same tame level and the $K_a$. This kernel commutes with
tensoring by finite-length $O$-modules.
\end{lemma}
\begin{proof}
Hartogs on the normal special fibre and induction using flatness
extend ordinary scalar functions uniquely across the boundary
at every thickness. For the induction lift the lower-thickness
extension on an affine open, then extend the difference on the
special fibre. Thus the constant readings are exactly boundary
restriction by injectivity of $O_r[[q]]\to O_r[[q]][1/q]$.
Affineness and boundary flatness give the exact sequence
\[
 0\longrightarrow\ordI\longrightarrow\ordV
     \longrightarrow C(\varprojlim_a\ordZ_a(\bar{\F}_p),O)
        \longrightarrow0.
\]
Indeed sections and the boundary kernels reduce surjectively.
The last module is flat and tensors to the continuous functions
with the new discrete coefficients by cyclic decomposition.

Take a kernel element at one sufficiently deep marking level modulo
$\vp^r$, and choose $b$ with $b\ge1$ and $p^bO_r=0$. The Hasse power
$p^{b-1}$ lifts canonically on this thickness by taking local lifts
of Hasse and raising to this power. They agree because congruence
modulo $p$ becomes congruence modulo $p^b$. Its marked scalar
is one. Extend by zero on the other open and closed pieces of
the Hasse open. Multiply by sufficiently high powers of this
section to \href{https://stacks.math.columbia.edu/tag/01PW}{clear denominators}
in the ideal of the flat boundary closure.
\href{https://stacks.math.columbia.edu/tag/0B5T}{Serre vanishing}
for the same ideal twisted by $\omega^j$
now lifts to $Y_a$ over $O$. The weight can be common for any
finite list.

For any generic cusp, even outside the ordinary open, take the
corresponding elliptic axis with arbitrary sufficiently divisible
width. It extends by properness on the normal curve. For a lifted
section $S$ and a high weight $h$ section $T$ nonzero at the cusp,
$S^h/T^j$ vanishes there. Its analytic scalar identity and boundedness
of $T$ by the positive expansion give $A_0(S)=0$. Conversely
a classical cusp form has zero central constant, since this term
is independent of the transverse variable and integration over
the remaining compact unipotent quotient gives the parabolic
constant. The same argument in reverse gives cuspidality of $S$.
\end{proof}

\step{One normalized trace.}
Write $N_p(\mathbf u)=\prod_{w\in\Sigma} N_{F_v/\Q_p}(u_w)$ for the deep
units, and $s_{\mathbf u}=\diag(1,1,(p\mathbf u)^{-1})$ on the
selected side. For marking depth $a\ge1$, on the product of completed arrays at $\ordX$
one contraction $U^{\rm arr}$ intertwines both evaluations.
\begin{equation}\label{eq:ord-U}
 \begin{aligned}
 U_h&=p^{(h-2)d}N_p(\mathbf u)^{h-1}
       \sum_{b,c\in R/pR}\act(U(b,c)s_{\mathbf u}),\\
 U^{\rm arr}\beta_j&=\beta_j U_j,\qquad
 U^{\rm arr}\beta_k^-=\beta_k^- U_k .
 \end{aligned}
\end{equation}
Indeed use multiplicative bases $z$ and $x,y$ on opposite sides,
with \'etale bases $e_1,e_2$ and $e_0$ dual to $x,y$ and $z$
under the trace pairing. Over the complete local base $A=O[[R^2]]$
lift the component idempotents of the torsion of the universal abelian scheme $B$
to obtain its constant \'etale quotient. Cartier duality on the dual
family gives the multiplicative kernel. The two lifts of
$e_1/p,e_2/p$ to selected $p$-torsion form a $\mu_p^{2d}$-torsor with ring $C'$. They span an $R/pR$-section
of the \'etale quotient. Take its image together with the entire
annihilator on the opposite side in $p^2$-torsion. This maximal
isotropic group gives an isogeny $f:B\to B'$ by
\href{https://www.kwlan.org/articles/cpt-PEL-type-thesis-revision.pdf\#page=231}{Lan, Lemma 3.4.3.1}.
Indeed for $f'f=p^2$, $(f')^\vee\lambda_B f'$ kills the new
$p^2$-torsion by isotropy since $f'(B'[p^2])=\ker f$ as fppf sheaves.
Division by $p^2$ thus gives a polarization with pullback $p^2\lambda_B$.
Transport tame data by $f/p$. By perfectness the multiplicative
kernel is exactly the opposite $p$-torsion. Thus $fz=Z$,
$fx=pX$, $fy=pY$ give target markings. The special target still
lies in $\ordX$. Take the lifts on the positive CM blocks. They are
unique on the special fibre since the torsor has one closed point.
For this lift the positive lattices pull back unchanged by $f/p$
and the selected negative lattice pulls back to $p$ times itself, with dual
change opposite. A rational block isometry returns this lattice
to the original $p$-lattice by Cayley approximation, fixing $x_*$
and changing only the tame representative.

The quotient with marking $(\mathbf u Z,X,Y)$ gives a map from
the target completed local ring to $C'$. Pull back the expansion and project to the degree-zero component, multiplying by
$N_p(\mathbf u)^{-1}$. This is integral. Indeed the torsor grading
has $p^{2d}$ rank-one pieces by flat local triviality, degree zero $A$, and multiplication
by any nonzero degree has trace zero. Thus projection equals trace
divided by $p^{2d}$ in characteristic zero. In that fibre the lifts
are $(e_1-cz)/p,(e_2-bz)/p$, exactly the right representatives in
\eqref{eq:ord-U} by elimination in $K_a$ and
$s_{\mathbf u}U(R)s_{\mathbf u}^{-1}=U(pR)$.
The inverse row action before $f/p$ takes $z$ to $p\mathbf u z$,
with the dual action opposite. Hence pullback by $f/p$ in the
target marking contributes $p^{-d}N_p(\mathbf u)^{-1}$ on
\emph{both} determinants (the opposite multipliers are one), giving \eqref{eq:ord-U}.
All maps preserve the uniform mass bound, also with
$\OO_{\C_p}$ coefficients by completed base change. The first
good split sums divided by the local residue size act likewise
by prime-to-$p$ isogenies of these CM points. The resulting
classical identities extend to \eqref{eq:ord-family} by density.
\endgroup

\section{Two readings of the same family}\label{sec:readings}

Use \eqref{eq:ord-family} at the fixed weight $k$. All local variables
here refer to \eqref{eq:three}. The section on the split side has
unnormalized upper triangular character $(\chi_2,1,\chi_1^{-1})$.
Write $Q_v=p^{[F_v:\Q_p]}$.

\step{Ordinarity.}
Right multiplication by $n(u,v,w)$ with integral entries preserves
\eqref{eq:three}. Replace $y$ by $y+vx$ and the phase changes by an
integer. For $C=pu_w$ move $\diag(1,1,C^{-1})$ in the right coset
average to the left of $w^\circ$. The multiplier is $\chi_2(C)^{-1}$
and the arguments become $a,(b+v)/C,(c+w+av)/C$. Averaging $w$
forces $x=Cx'$. Put $y=y'+vx'$ and average $v$, forcing $s=Cs'$.
The Jacobian cancels $|C|^{-2}$ and the remaining multiplier is
$\chi_+(C)/\chi_2(C)=\chi_1(C)$. Density extends the identity.
Thus \eqref{eq:ord-U} gives the normalized local eigenvalue
$Q_v^k N_v(u_w)^{k-1}\chi_1(pu_w)$, with $N_v=N_{F_v/\Q_p}$.
Its $p$-adic image is $\wh\lambda(h_w)/\eps(h_w)$.
At a good split place the normalized first inverse coset divided by
the residue size gives
$q_l^{-1}\lambda_{\bar l}(\pi_l)^{-1}+1+q_l\lambda_l(\pi_l)$
by the half-modulus factors, with the inverse representation on the
opposite side. Varying $\gamma$ gives on the same array the
eigenvalues $L_*$ and $\tau(\Fr_l)$. Indeed the $\wh\alpha\gamma$
separate measures by untwisting and finite Fourier inversion.

\step{The zero reading.}
Write $J_\omega(\sigma,z)=\int_o\omega(x)|x|^{\sigma-1}e(zx)\,dx$.
For $|z|$ sufficiently large this is
$\omega(z)^{-1}|z|^{-\sigma} Z_{d_v}(\sigma,\omega)$, where
$Z_{d_v}(\sigma,\omega)=\int_{K^\times}\omega(x)|x|^\sigma
\wh{\omega\one_{o^\times}}(x)d^\times x$.
Indeed average over units and extend the rescaled integration to
the compact support of the transform. Use $(\chi_+,-1)$ and $(\chi_1,0)$.
For $|b|>1$ put $x=y/b-z$ in \eqref{eq:three}. This gives
\[
 F=\chi_1(t)\one_o(a-c/b)\chi_1(b)|b|^{-1}
                      J_{\chi_+}(-1,b) J_{\chi_1}(0,c).
\]
Taking $a=s_0+c/b$, the upper triangular matrix with diagonal
$-b,-c/b,-1/c$ and successive superdiagonal entries $1,-1$
takes $w^\circ n(a,b,c)$ to a matrix with rows
$(0,1,0),(1,s_0,0),(1/c,a/c,1)$.
Let $|b|,|c|$ tend to infinity. Smoothness, the induction law
and upper triangular elimination in $H\in\GL_2(o)$ give
\begin{equation}\label{eq:readzero}
 f_v(\diag(H,u))=\one_{o^\times}(H_{21})
      \chi_1(-t/u)\chi_2(\det H/H_{21})
            Z_{d_v}(-1,\chi_+) Z_{d_v}(0,\chi_1).
\end{equation}
Here $s_0=H_{22}/H_{21}$ is integral precisely on the support,
with vanishing at $H_{21}=0$ by continuity. This includes conductor
drops of either character or their product.

In \eqref{eq:lower} only the standard line contributes to the
constant term. Every other rational line is the last row of precisely
one $w_l n_3(b,x)$. Unfolding the center gives zero at infinity
by the integral of $(x+z)^{-k}$ on $\R$ with $\Im z>0$.
Absolute convergence follows by the compact-unipotent unfolding,
with bound $(1+c|b|^2)^{1-k}$ after real integration.
The zero coefficient is independent of the transverse coordinate.

Let $A_i$ be any constant reading in \eqref{eq:ord-axis}.
Outside the above supports it is zero. Otherwise, up to a fixed
nonzero scalar, its moment at $\wh\alpha\gamma$ is
\[
 \jmath\!\left(\lambda_f(y_i)
 L_{\rm fin}^{(pS')}(0,\lambda)
 L_{\rm fin}^{(pS)}(-1,\lambda_+\tau_{M/F})
 \prod_{v\mid p} Z_{\kappa_v}(0,\chi_1) Z_{d_v}(-1,\chi_+)\right).
\]
Indeed take $((y_i)_w,(y_i)_{\bar w})=
(-t d_v/(\kappa_v u),\det H/H_{21})$ since changing the phase
from $\kappa_v$ to $d_v$ contributes $\chi_1(d_v/\kappa_v)$.
Elsewhere take the inverse last-row scalar in the decomposition
by $P_3$ above, spherical or on $w_l J_v$.
By \eqref{eq:katz-moment} the residual multiplier after removing the
translation and the Katz moment depends only on $\gamma|_{C_0}$,
since diagonal ideles are fixed by conjugation.
Take a group retraction $\pi_0:\G\to C_0$, possible by freeness of $N$.
For $G_0=\Tw_{\wh\alpha}P'$ and
$F_i=\Tw_{\wh\alpha}([a(y_i)]^{-1}A_i)$, where twisting means
$\Tw_\chi f(\nu)=f(\chi\nu)$, finite Fourier inversion gives
\[
                    F_i\,\pi_0(G_0)=G_0\,\pi_0(F_i).
\]
Since $\pi_0(G_0)(1)\ne0$, untwisting gives $A_i\in\ra$ for every
$i$. No univariate interpolation of the residual multiplier is needed.

\subsection*{Why the positive readings are faithful}

We translate one nonzero measure through finitely many characters
of $N$. The finite character in the test vector will be independent
of the varying moment.

\step{The period.}
Write $\mathcal U$ for the Heisenberg group of $n_3(B+\vartheta A/2,x)$.
Its central cross term is $(AB'-BA')/2$.
Put $e_\beta(x)=\mathbf e_F(\beta x)$ for $\beta\gg0$ and use
\[
 \rho_\beta(A,B,x)\phi(z)=e_\beta(x+Bz+AB/2)\phi(z+A),\qquad
 \Theta_\phi(n)=\sum_{z\in F}(\rho_\beta(n)\phi)(z).
\]
Give additive and unipotent quotients by rational points volume one.
Periodization is an isometry. Indeed, write a central function on
$[\mathcal U]$ as $e_\beta(x+AB/2)h(A,B)$. Its $B$-Fourier
coefficients are $c(A+z)$, $z\in F$, with $c(A)$ the constant
coefficient, by left rational translation. Apply Parseval and unfold
in $A$. For the displayed periodization $c=\phi$.

For a holomorphic central projection at $(i,0)$, $h$ at any finite
argument is
$g_\beta(A_\infty)H(B_\infty+\vartheta A_\infty/2)$ with $H$ entire
and $g_\beta=\exp(-\frac\pi2\sum_\sigma\beta_\sigma d_\sigma A_\sigma^2)$,
$d_\sigma=\Im\vartheta_\sigma$. Indeed the shifted height contributes
$\exp(-\pi\sum_\sigma\beta_\sigma|B+\vartheta A/2|_\sigma^2/d_\sigma)$.
Integrating the Cauchy--Riemann equations over $B$ gives
$(\partial_{A_\sigma}+\pi\beta_\sigma d_\sigma A_\sigma)c=0$.
Thus $c=g_\beta\otimes\phi_f$. A fixed compact open stabilizer
gives a common finite period lattice for $\phi_f$ by translation
and a common compact support by modulation, hence a finite-dimensional
space. Conversely periodization of such a Gaussian times a finite
Schwartz function has the required form by expanding the square,
with normal convergence on compact sets. This proves the identification.

At the split places outside $S$, including $p$, choose one side,
the prescribed side above $p$. At index $m$ change the local model by
\[
 (P_v\phi)(z)=\int_{F_v}\mathbf e_v(mt(z^2/2-zu+u^2/4))\phi(u)\,du,
 \qquad t=\vartheta_w .
\]
It is unitary since $mt$ generates the inverse different. Direct
substitution with $a=A/2-B/t,\ b=B+tA/2,\ c=x+ab/2$ gives
\[
 \rho_m(n)\phi(z)=\mathbf e_v(m(c+bz))\phi(z+a),\qquad
 S_y\phi(z)=|y|^{1/2}\phi(yz)
\]
where $S_y$ implements conjugation by $t(y)=\diag(1,y,1)$,
writing $y$ also for the first component of a norm-one element.
The change preserves Haar measure. Integrality at split $p$ is imposed
in the matrix coordinates $a,b,c$. At two the old integral box need not
map into that box. The Fourier conjugation is over $\C$ and fixes $\one_o$ almost everywhere.
Use the original model elsewhere. Denote evaluation of the resulting
periodization at one by $\mathcal L$.

\step{A single space for all twists.}
For a finite character $\mu$ of $N$, take $\Phi^\sharp_\mu$ with
real factor $g_m$, with $\one_o$ away from $p$, and at $v\mid p$ with
\[
 \Phi^\sharp_{\mu,v}=\overline{I_{K_{\mu,v}^{-1}}},\quad
 I_\xi(z)=\int_{o^\times}\xi(u)e(zu)\,du,\quad
 K_{\mu,v}=\psi_{\bar w}\mu_w^{-1}.
\]
At $v_*$ apply one fixed Heisenberg translation so that
$\mathcal L(\Phi^\sharp_1)\ne0$. This is possible by the
isometry and density of $\mathcal U(F)\mathcal U(F_{v_*})$ in
$\mathcal U(\A_F)$ by additive strong approximation. At each
bad or inert place the prescribed vector spans the invariant line
for $A\in o,\ B,x+AB/2\in(mo)^\vee$, conjugated by this translation
at $v_*$. This follows by translation and modulation. A good inert
torus normalizes that subgroup. At $S$ now take $J_v$ inside it
and $C_v\subseteq V_v$ open normalizing it.

For a divisor $D$ on the chosen split sides outside $S$ let $y_D$ be
the uniformizer idele there and one elsewhere, $t_D=y_D/y_D^c$,
and $S_D$ the corresponding dilation. The divisors map onto the
finite quotient of $T(\A_{F,f})/T(F)$ by $\prod_{v\in S}C_v$ and
torus units elsewhere. Indeed use approximation on $y/y^c$ at $S$
and $p$, and remove the units. Fix representatives $\mathcal D$
including zero with $t_{D,p}=1$. The columns
\[
                b_\mu(D)=\mu(y_D)\overline{\mathcal L(S_D\Phi^\sharp_\mu)}
\]
belong to one finite-dimensional space of functions transforming
on the kernel by a fixed unitary character.
To see this, write $t_k=\sigma c$ on the kernel, with $\sigma$
rational and $c$ in the compact group. Rational torus conjugation
acts unitarily on the period space, fixing evaluation at one. It
preserves the holomorphic condition by rotation of the radial Gaussian
times an entire function. After removing the dilation $S_\sigma$
at the chosen split places, the operator commutes with the Heisenberg
actions there. Elsewhere it preserves the indicated fixed lines.
Putting $\one_o$ at every chosen split place now determines one
line, so the operator is a scalar phase there and on its translates
and modulations, which span by finite Fourier inversion. In $S_c$
the only $\mu$-dependent multiplier is $\prod_{v\mid p}\mu_w(c_w)
=\mu(y_k)$, as follows. The minus images of $y_k$ and
$i_\Sigma((c_w)_{w\mid p})$ have the same square $\pi_-(c)$,
since the compact units away from $p$ disappear. Cancel in the
torsion-free group $N$ before evaluating $\mu$. This multiplier
cancels after conjugation. Evaluation
on $b_1(0)\ne0$ proves independence and multiplicativity of the phase.
Hence shifts $\mathsf T_e b(D)=b(D+e)$ commute and are unitary on
this space.

\step{The test uses actual coefficients.}
Write $c_\alpha:\G\to C'=\wh\alpha(\G)$ and
$w_\alpha:C'\hookrightarrow 1+\m_O$. The joint map
$(c_\alpha,\pi_-):\G\to C'\times N$ is injective of finite index,
since $\wh\alpha^2|_{C_0}=\eps^k|_{C_0}$.
Write $\gamma=(\zeta\circ c_\alpha)\nu$ with $\zeta,\nu$ finite on
$C',N$, and take an independent finite $\eta$ on $N$.
Set $\mu=\nu\eta$, $R=p^a$, $M_0=mR^2$, and
$\sigma_R n_3(w,x)=n_3(Rw,R^2x)$. For $a$ sufficiently large in
terms of $\eta$, at $v\mid p$ put $L=2v(R)\ge a(\eta_w)$ and use
$f^0(z)=\eta_w(z)\one_{v(z)=-L}$. Replace the $p$-factors of
$\Phi^\sharp_\mu$ by $f^0(z/R)$ to get $\Phi^0$.
This vector is independent of $\zeta,\nu$ and is fixed by the
integral unipotents for the scaled action, since $M_0d_v=R^2$.
For $D\in\mathcal D$ consider
\[
 I_D=\int_{[\mathcal U]}G_\lambda(n\,t(t_D))\,
    \overline{\mathcal L(\rho_m(\sigma_R n)S_D\Phi^0)}\,dn .
\]
Only the central projection of index $M_0$ contributes. These
projections for $G_\lambda$ have a common finite-place stabilizer
by integral unipotent invariance above $p$ and the fixed tame level.
Their space is finite dimensional by the Gaussian description.
Evaluations at $(0,-b_i,0)$ supported at $v_*$ span its dual.
Indeed take $b_i\in F$ integral to the stabilizer depth elsewhere
finite. By rational translation these evaluate at the real arguments
$(0,b_i,0)$, dense on that real slice by approximation. The identity
theorem in each variable and rational translation then determine the
whole function, using density of $F$ in its finite adeles.
Choose a finite spanning set. Hence $I_D$ is a fixed complex linear
combination of the corresponding $A_{M_0,g,I,1}$, absorbing the
exponential at $i$. This uses the ordinary axis at the original
representative with trivial $p$-part.

Let $J_a$ be the ideal of those finite readings, and set $c_R=-tR$
on the chosen $p$-side and one elsewhere. By \eqref{eq:ord-axis},
with $c_{\rm ev}=2^{-d}D_F^{3k/2-2}C_*$, the vector of values
\begin{equation}\label{eq:posread}
 (F_{\eta,a}(w_\alpha\zeta,\nu))_D=
     c_{\rm ev}\,\mu(y_D)\nu(c_R)^{-1}\jmath(I_D)
\end{equation}
is given by elements of $J_a$ extended to $O[[C'\times N]][1/p]$
after a finite coefficient extension. Indeed the $\nu$-multiplier
is just a fixed negative translation. Only finitely many complex
scalars from the evaluation are transported by $\jmath$.

\step{The open orbit.}
We claim that, for each fixed $\eta$, for all but finitely many
$\zeta$ and every $\nu$, the column in \eqref{eq:posread} is
\begin{equation}\label{eq:splitcolumn}
       c_{\rm ev}\,\jmath\big(A_{\eta,a}(\zeta)b_{\nu\eta}\big)
\end{equation}
for an invertible operator in the algebra of shifts, independent of
$\nu$. Unfold \eqref{eq:lower}. The closed orbit has zero period.
The remaining lines give the integral of
$f(w^\circ n)\overline{\mathcal L(S_D\rho_m(\sigma_R n)\Phi^0)}$
on $\mathcal U(\A_F)$ times the scalar in \eqref{eq:lower}, by
conjugating through $t(t_D)$ after unfolding.
At $S$ choose $J_v$ stable by unit dilations, possible by taking
small coordinate balls. The input is fixed on $\sigma_R J_v$,
and each factor after cancellation of the torus volume is
$\lambda_v(-1)\vol J_v$, independent of $\nu$.

At infinity with $M=\sigma(M_0)$, $d_0=\Im\vartheta_\sigma$,
the integrand takes the form
\[
 (x+i(1+|w|^2/(2d_0)))^{-k}
          e^{-2\pi iMx}e^{-\pi M|w|^2/d_0}\overline{H(w)} .
\]
Angular averaging leaves $H(0)$, restoring the real Gaussian in
the period. Real inversion in $x$ and the Gaussian integral give
$(-2\pi i)^k M^{k-1} e^{-2\pi M}d_0/(2M\Gamma(k))$,
apart from the common nonzero Haar normalization.

At a good inert place the norm of the last row is $\le q^i$
exactly on $x\in\pi^{-i}o,\ w\in\pi^{-\lfloor i/2\rfloor}\OO_{M_v}$
by the two independent integral coordinates. Expand the spherical
vector by these balls, with coefficients $(1-X)X^i$,
$X=\lambda_v(\pi)$. Central integration retains just $i=0$,
which fixes the input. The result after normalization is
$(1+qX)^{-1}$, independent of $\nu$.

At a good split place put $X=\lambda_w(\pi),Y=\lambda_{\bar w}(\pi)$.
The last row and the last two rows wedged have respective norms
$q^i=\max(1,|a|,|c|),\ q^j=\max(1,|b|,|c-ab|)$.
The spherical value $X^iY^j$ expands in pairs of upper bounds with
coefficients $(1-X)(1-Y)X^iY^j$. Scaling by $R$ preserves these
regions. If both bounds are positive, central integration gives
zero. When $j=0$, $b,c-ab\in o$ and the phase is trivial on
$z+a\in o$, giving $\one_{\pi^{-i}o}$. For $i=0$, integrating $b$
gives $q^j\one_{\pi^j o}$. These are respectively
$q^{i/2}S_{\pi^i}\one_o$ and $q^{j/2}S_{\pi^{-j}}\one_o$.

For the elementary divisor $e_v$ set
\[
       P=q^{1/2}X\,\mu_w(\pi)^{-1}\mathsf T_{e_v},\qquad
       Q=q^{1/2}Y\,\mu_w(\pi)\mathsf T_{-e_v}.
\]
Both are independent of $\nu$ and have norm $q^{-(k-1)/2}$.
Counting the origin once gives
$(1-qXY)(1-P)^{-1}(1-Q)^{-1}$.
The spherical pullback and $\cN_k$ cancel the scalar factors
$(1-X)(1-Y)(1-qXY)$.

\step{The one remaining shell.}
At $v\mid p$ abbreviate $M'=M_0d_v=R^2$, $K_0=K_{\mu,v}$,
$\theta=\chi_1 K_0$. On units $\theta=\chi_+\eta_w^{-1}$
since $\alpha$ and $\zeta\circ c_\alpha$ are unramified on the
opposite side. It is independent of $\nu$.
The exceptions $a(\theta)=0$ exclude only finitely many $\zeta$,
since the selected units have open image in $C'$.
Set
\[
 H(z)=\int F(a,b,c)e(-M'(c+bz))\overline{f^0(z+a)}\,da\,db\,dc .
\]
Take the positive transform in $z$ and invert in $a,c$ in
\eqref{eq:three}. This sets $x=-M'$, $y=h-M'b$, so the
character argument $y-bx$ is simply $h$.
Since $\wh{\overline{f^0}}$ is supported in $o$, changing $b$ to
$h-M'b$ and inverting once more gives
$\overline{f^0(s/M')}$ and therefore
\[
     \wh H(h)=q^L\chi_1(t)\eta_w(M')
                      \frac{\chi_1(h)}{|h|} I_\theta(h/M').
\]
If $n=a(\theta)>0$, the transform $I_\theta$ lives on exactly
valuation $-n$, by unit translation and Fourier inversion.
Put $h_0=M'\pi^{-n},\ j=v(R)-n,\ u_0=-h_0/(R\pi^j)$.
Inverting on $h_0o^\times$ gives
\[
 H(z/R)=q^{L+j/2}\eta_w(M') I_\theta(\pi^{-n})
    \chi_1(th_0)K_0(u_0)\,
             \overline{(S_{\pi^j}\Phi^\sharp_{\mu,v})(z)}.
\]
Here $\chi_1\theta^{-1}=K_0^{-1}$, also if $K_0$ is unramified.
In \eqref{eq:posread} the dilation supplies
$\mu_w(\pi)^{-j}\mathsf T_{e_v}^j$. All $\nu$ factors now cancel
by $th_0/u_0=-tR\pi^j$. This proves the asserted invertibility.

For completeness, on split shells the absolute bound is
$O(q^{-k(i+j)/2})$ by Iwasawa decomposition, with volumes at most
$q^{i+j+\min(i,j)}$. On good inert balls the volumes are
$q^{i+2\lfloor i/2\rfloor}$. The bounds outside integral regions
are summable. In computing $\wh H$ the absolute integral is bounded
by $\|F\|_1\|f^0\|_1$, and inversion in $a,c$ uses a continuous compact
density with integrable transform for almost every $b$.
To pass an integral through $\mathcal L$, first keep an extra left
argument of the periodized function. The isometry permits the
integration in $L^2$. For Schwartz output both sides are continuous,
by boundedness on the compact quotient, so evaluate at one.
Truncate the good expansions first, then use absolute convergence on
the integral side and norm convergence of the products of shift
operators and their inverses on the finite-dimensional side.
All these limits precede $\jmath$.

\step{Saturation.}
Choose a common left eigenfunctional for the shifts nonzero on $b_1$.
Applying it in \eqref{eq:splitcolumn} gives $V_{\eta,a}$ in the
extended ideal of the positive readings, with
$V_{\eta,a}(w_\alpha\zeta,\nu)=c_{\eta,a}(\zeta)\beta_{\nu\eta}$,
where $c_{\eta,a}(\zeta)\ne0$ at the indicated points and
$\beta_1\ne0$. Fix one nonexceptional specialization with $\eta=1$.
Dividing that specialization by its value at $\nu=1$ gives a bounded
measure $B$ on $N$ with $B(\mu)=\beta_\mu/\beta_1$.
Consequently
\[
     V_{\eta,a}=d_{\eta,a}\Tw_\eta B,\qquad
 d_{\eta,a}=V_{\eta,a}(\,\cdot\,,\eta^{-1})\ne0
                         \quad\text{on the positive coordinate}.
\]
Indeed multiply the difference by $[u]-w_\alpha(u)$ for a nonidentity
$u\in C'$ killed by all the finitely many exceptional characters,
untwist and use finite Fourier inversion, then cancel in the domain.

Scale $B$ to be integral with a unit mass on some coset of $p^bN$.
Restriction to that coset has unit augmentation and is a linear
combination of $\Tw_\eta B$ for $\eta\in\wh{N/p^bN}$ after finite
extension and inverting $p$. Only now take a common $a$ large enough
for this finite list. Thus the extended ideal contains the product
of the nonzero $d_{\eta,a}$. Clear denominators, project onto a
nonzero coefficient of the finite scalar extension, and take the
determinant norm from $O[[C']]$ to $O[[C_0]]$. The norm belongs to
the original ideal by faithful flatness of the finite-index inclusion
of completed group rings. This proves the mass assertion by
Section~\ref{sec:ord-geometry}.

\section{Why one ordinary line survives}\label{sec:classical}

We verify the classical assertion of the comparison criterion for $d\ge2$.
We use geometric reciprocity, $\HT(\eps)=-1$, and $\jmath$ to read
complex eigenvalues $p$-adically. The group of isometries of the
three-dimensional space is quasi-split. Indeed an isotropic line and
its orthogonal plane give a full flag. We restrict classical cuspidal
sections to the indicated isometry components. A positive rational
similitude identifying two such representatives must be a unit
everywhere finite, hence one. The right cosets for our Hecke operators
agree on restriction. For a similitude level $H$ and a representative
$s$ it suffices that the centralizer of $s$ in $H$ realize the multipliers
of $H$. At $p$ let the multiplier act on the isotropic multiplicative
lattice and trivially on the paired lattice, and at a good split prime
on the opposite side alone. Keep the given level elements elsewhere.
The same statements hold on passing to evaluation images.

\step{The real place.}
In ball coordinates $Z\in\C^2$ for signature $(2,1)$ write
$g=\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)$ and
$J(g,Z)=(CZ+D)^2/\det g$. The negative line and its orthogonal plane
have columns $\binom Z1,\binom{I_2}{Z^*}$. The latter coordinates
are conjugated in the complex torus. Consequently the pullback factor
of the absolute top differential is
$(\overline{\det(A+BZ^*)}(CZ+D))^{-1}=J(g,Z)^{-1}$.
The lift of a holomorphic section of total weight $j\ge4$ has right
$K$-type $W(\diag(A,D))=(\det A)^jD^{-j}$, killed by
$F_i=E_{3i}$ for $i=1,2$. These equations persist under spectral
projection, which intertwines the right action on smooth vectors.
The root order $(3,1,2)$ gives the infinitesimal character
$(j,j,-j)+(0,-1,1)=(j,j-1,1-j)$.

Here is the sign check needed for
\href{https://webusers.imj-prg.fr/~michael.harris/CBCM.pdf\#page=42}{Labesse's condition $(*)$}.
For a holomorphic $W$-vector $v$ in an irreducible unitary $\pi$
and any $W$-vector $w$, the function
$g0\mapsto J(g,0)^j\langle\pi(g)v,w\rangle$ is holomorphic by the
two annihilation equations and the cocycle identity. It is rotation
invariant, hence constant. The resulting matrix coefficient has modulus
$(1-\|g0\|^2)^j$ for $w=v$ of norm one. The invariant volume has
density proportional to $(1-\|Z\|^2)^{-3}$, so this is a discrete
series. Cyclicity and the matrix coefficient determine the representation
and give multiplicity one for $W$.

On any irreducible unitary representation consider
$(W^\vee\otimes\pi\otimes\bigwedge^a\langle F_1,F_2\rangle^\vee)^K$.
Write $e_i,\iota_i$ for creation and contraction. For
$\partial=\sum e_iF_i$, using $F_i^*=-E_{i3}$ gives
\[
 \partial\partial^*+\partial^*\partial
 =\sum F_i^* F_i+\sum_{i,l} e_i\iota_l(E_{li}-\delta_{il}E_{33})
 =\sum F_i^* F_i+a(2j-3).
\]
On invariants one substitutes $j\delta_{il}-e_l\iota_i$ and $-j+a$
for the two compact actions. The alternating dimension is therefore
one on our discrete series and zero elsewhere on the unitary dual.
It is a trace of a compactly supported pseudo-coefficient by
\href{https://www.numdam.org/article/ASENS_1990_4_23_2_193_0.pdf\#page=21}{Clozel--Delorme, Lemma 6(3) and Proposition 4}.
Indeed it uses finitely many $K$-types and vanishes on proper parabolic
inductions. In the compact picture the alternating exterior factor
vanishes on the compact Levi, which fixes the nonzero projection of
a split direction onto $\langle F_1,F_2\rangle$.
Taking products gives the required nonnegative traces.

\step{Transfer.}
By \href{https://webusers.imj-prg.fr/~michael.harris/CBCM.pdf\#page=43}{Labesse, Corollary 5.3},
a cuspidal constituent transfers to conjugate self-dual discrete blocks
on general linear groups over $M$, with local base change at unramified
and split places and matching infinitesimal characters. The split assertion includes ramified
representations at $p$. The second matrix coordinate gives the dual,
since $g_1J_3\,{}^tg_2=J_3$. The bad set is uniform.
At a prescribed good inert place use the spherical unit in both
transfers by Theorem 4.2 there, and compact idempotents admitting
the constituent elsewhere in the separated trace identity.
Nonnegative archimedean traces give a positive left side, so some
transferred term is spherical there. Rigidity on p.~44 identifies
the same general linear transfer for all these choices. Auxiliary extensions of the
quadratic character can be chosen unramified there. Indeed prescribe
odd angular characters at infinity and the quadratic character on
base ideles. Take conjugation-stable finite unit level, full off
$pS'$, on whose base-field intersection the finite quadratic
character is trivial. Deepen at $p$ to exclude nonidentity global
roots of unity.
A principal relation then has $x/x^c$ a root of unity at that level,
so $x\in F^\times$. Extension over the finite idele class quotient
gives the assertion.

By \href{https://www.numdam.org/article/ASENS_1989_4_22_4_605_0.pdf}{M\oe glin--Waldspurger}
each block comes from a conjugate self-dual unitary cuspidal $\Pi$
of rank $m$ and a string of length $b$ with modulus twists
$(b-1)/2,\ldots,-(b-1)/2$. Length three is impossible.
For length two the underlying character $\lambda$ has infinity type
$(z/|z|)^{2j-1}$, since only $j,j-1$ are consecutive.
The remaining character has type $(z/\bar z)^{1-j}$.
Use the inverse $p$-adic avatars of the three algebraic characters
$\lambda|\cdot|^{1/2},\lambda|\cdot|^{-1/2}$ and the remaining one.

If all lengths are one the same corollary identifies the actual
infinity parameters. For each block use
$\Pi'=\Pi^\vee|\det|_M^{(m-1)/2}$ with multiplier $|\cdot|_F^{m-1}$.
Writing $t_1>\cdots>t_m$ for the chosen exponents in $\Pi^\vee$,
a subset of $\{j-1,1-j,-j\}$, the dominant integral weights are
$a_{\sigma,m+1-i}=1-i-t_i,\ a_{\bar\sigma,i}=i-m+t_i$.
This verifies regular algebraicity after the half-sum shift.
Apply \href{https://doi.org/10.24033/asens.2212}{Barnet-Lamb--Gee--Geraghty--Taylor, \emph{Local-global compatibility for $l=p$, II}, \S1 and Theorem A}
to these essentially conjugate self-dual cuspidal representations,
using the weights and the full comparison away from $p$ recalled
in \S1.
The local normalization $|\det|^{(1-m)/2}$ cancels the twist, and
$\eps^{1-m}\eps^{m-1}=1$.

In both cases the direct sum $\sigma$ satisfies
$\sigma^c\simeq\sigma^\vee$. It is unramified off $pS'$, after
including the fixed bad set. Indeed at good places the constituents
are spherical by compact invariants and Iwasawa decomposition, and
away from $p$ the comparison retains monodromy. The first split
coset for the inverse uniformizer divided by $q_l=Nl$ gives
$\tr\sigma(\Fr_l)$ by Satake, and the opposite coordinates give
the dual. Take stable lattices over finite extensions. For the
coefficient field one may also use compactness of the image and
Baire's theorem on the countably many finite extensions of $\Q_p$.
At $w\in\Sigma$ we have a potentially semistable representation
(\href{https://perso.ens-lyon.fr/laurent.berger/articles/article02.pdf}{Berger, \emph{Invent. Math.} 148 (2002)}) with weights
$\{1-j,j-1,j\}$ at every embedding and the dual semisimple Weil
parameter. At $p$ only this last, weaker, compatibility is needed.

\step{From one scalar to a line.}
At $v\mid p$ put $K=F_v=M_w$, $n=[K:\Q_p]=ef$, $Q=p^n$,
$x=pu_w$, $s=\diag(1,1,x^{-1})$.
Let $U_0$ be the integral unipotent radical of the upper parabolic
of type $(2,1)$. For $a\ge1$, on vectors fixed by $K_a$ (the preimage of this
radical modulo $p^a$) the raw coset operator and the normalized
Jacquet projection $P_0$ satisfy
\[
 C^b=Q^{2b}e_{U_0}\act(s^b),\qquad P_0 C=Q\,sP_0 .
\]
Indeed elimination gives the Iwahori decomposition of $K_a$,
$sU_0s^{-1}\subset U_0$ gives absorption of averages, and the
half-modulus is $Q^{-1}$. A vector killed by $P_0$ is a sum of
unipotent differences, killed by some $C^b$ since
$s^{-b}U_0s^b$ exhausts the radical. Thus the nonzero generalized
eigenspaces inject into the normalized Jacquet module.

Embed the local constituent into normalized induction from its
supercuspidal support $(\tau_i)$. By
\href{https://www.numdam.org/article/ASENS_1977_4_10_4_441_0.pdf\#page=9}{Bernstein--Zelevinsky, 2.3, 2.5 and 2.12},
$s$ on this Jacquet module is killed by
$\prod_{\rk \tau_i=1}(Z-\tau_i(x)^{-1})$, where rank denotes
the size of the general linear group.
Indeed in the geometric lemma no row of a supercuspidal factor may
split. Exactly one size-one row supplies the last column, once for
each choice, and the product kills the filtration.
By \href{https://people.math.uni-bonn.de/scholze/LocalLanglands.pdf\#page=3}{Scholze, Theorem 1.2(b)--(d)},
each such $\mu=\tau_i$ contributes $\mu^{-1}$ to the Weil parameter
of $\sigma$. The normalized eigenvalue in \eqref{eq:ord-U} has local
factor $Q^{j-1}N_{K/\Q_p}(u_w)^{j-1}\mu(x)^{-1}$.

If $a_1\le a_2\le a_3$ are Frobenius valuations, weak admissibility
for $\sigma$ and its exterior square gives
\[
                a_1\ge f(1-j),\qquad a_1+a_2\ge0 .
\]
Indeed over a finite Galois semistable extension of absolute residue
degree $f'$ the valuations for $\varphi^{f'}$ are $(f'/f)a_i$,
by taking a common power killing finite descent. Split the embeddings
in the coefficients. A least-slope eigenline on one component is
killed by monodromy, which lowers slopes.
Transporting it around the components gives a subobject whose
Newton slope is $a_1/f$, at least the average of its induced
filtration jumps. The same argument works for the exterior square.
As $v_p(\mu(p))=e v_p(\mu(\pi_K))$ by smoothness on units,
$(j-1)n-v_p(\mu(p))\ge0$. A unit product forces equality at
every place. Then $a_1=f(1-j)<0$ and $a_2>0$.
The lowest line is unique, descent stable and weakly admissible,
since every induced jump must equal $1-j$. By
\href{https://webusers.imj-prg.fr/~pierre.colmez/CF.pdf}{Colmez--Fontaine}
and descent this is a genuine subrepresentation, whose character is
\[
       \alpha_w(\Art_K y)=\mu(y)^{-1}N_{K/\Q_p}(y)^{j-1}.
\]
Indeed $\alpha_w\eps^{1-j}$ corresponds to the smooth unit-valued
$\mu^{-1}|\cdot|_K^{1-j}$. Thus $\alpha_w$ has weight $1-j$
and Weil character $\mu^{-1}$, which characterize that line
(\href{https://math.stanford.edu/~conrad/papers/locchar.pdf\#page=35}{Conrad, Appendix B}, with reciprocity inverted).
The corresponding root of the annihilating polynomial is simple by
valuation, so the local operator is scalar on its generalized
eigenspace. Together with the commuting spherical actions this
gives joint semisimplicity, also on invariant images. One constituent
of a joint system suffices simultaneously for all places.
Conjugate duality gives the required opposite quotient.

Finally a global stable line of the forbidden kind has rational-unit
exponent at least $(j-1)[M_v:\Q_p]$ at \emph{every} $v\mid p$.
On the opposite side its weights must belong to the kernel of the
opposite quotient, hence are $\le1-j$. Use here that the exponent
on rational units is minus the sum of the labelled weights, up to
a finite character. Indeed the determinant of induction to $\Q_p$
has this weight sum and is the transferred character times a sign.
Transfer on rational units is inclusion, and a weight-zero de Rham
character of $\Q_p$ has finite inertia by local algebraicity.
At a good fully split
rational prime $l$, each inverse Satake root has complex modulus
at least $(l+2+l^{-1})^{-1}$ by the spherical polynomial and
unitarity. More precisely both normalized first coset operators
have norm at most $l+1+l^{-1}$, and the determinant has modulus one.
The root bound follows by dividing the polynomial by its leading
power and summing a geometric series. Applying global reciprocity
to $l$, with finite unit images away from $pl$, would give a product
of moduli at least
$(l^{j-1}/(l+2+l^{-1}))^{2d}>1$, impossible.

\section{Descent and the characteristic ideal}\label{sec:finish}

The rank-one calculation supplies the two nonvanishing tests of
Propositions~\ref{prop:norm} and~\ref{prop:transfer}. For $d\ge2$,
the marked family, its two Fourier readings and Section~\ref{sec:classical}
supply the ordinary input. These propositions and
Theorem~\ref{th:rigid} give the integral assertion in this degree.

\begin{corollary}[Recovery by duality]\label{cor:recover}
In the proper-ideal case of Proposition~\ref{prop:transfer} one has
\[
 \mathfrak c=\ra=\La\cap D'S_+^{-1}\La,\qquad
 Y^\dagger\otimes A\simeq e_2(\rr/\rr^2)e_3,\qquad
 Y\otimes A\simeq\Hom_A(e_2(\rr/\rr^2)e_3,A).
\]
Here $Y,Y^\dagger$ are the two strict modules of the fixed single
character at $S'$ over $\La_0$, $B$ their chosen square presentation,
and $A$ the final total quotient ring of the proof of
Proposition~\ref{prop:transfer}. All surviving multiplicities are retained.
\end{corollary}
\begin{proof}
The same omissions give $(D')=(P')$, so the inclusions squeeze
the saturated ideals to equality. Factor the small-ring determinant
over $\La_0$. Removing precisely its positive prime factors gives
a generator for $\ra$ after extension. Indeed a height-one factor
upstairs meeting the positive subring extends from that subring.
If it divides a small irreducible, it contains each coefficient
of the latter in any splitting of the negative variables.
Its contraction has height one by flatness, and thus contains a
nonzero small positive coefficient. Conversely positive factors
remain positive. Use faithful flatness to contract back.

Thus $A$ is a product of $L/(D')$ for the surviving height-one
DVRs $L$ of $\La_0$. On such a factor of length $e$ the surjection
onto $M_2=e_2(\rr/\rr^2)e_3$ has source of length $e$ by the
determinant. Its target has length at least $e$ since its Fitting
ideal is zero, by elementary divisors over $L$. It is an isomorphism.
For the two cokernels of $B^t,B$ the pairing
$x^t\operatorname{adj}(B)y\bmod D'$ is perfect by the same elementary
divisors. This proves the second identification. The argument uses
equality only here, after proving the main comparison.
\end{proof}

\step{Degree one.}
Choose a prime $q\ne p$ and two independent totally real cyclic
extensions of $\Q$ of degree $q$, split at $p$ and ramified at
distinct new primes. Take the degree-$q$ cyclotomic subfields at
primes splitting in $\Q(\mu_{2q},p^{1/q})$ away from the old
ramification. For a fixed finite character $\psi$ include all new
primes in the common omissions. For a line $W$ through zero or the
whole character plane $\F_q^2$ let $L/M$ be the associated extension
and take the induced type. The upstairs tower maps onto $\G$ by
restriction, since the two downstairs towers retain their signs and
$q$ is prime to $p$. Denote this map by $j$.

Over $\La[1/p]$ the two product identities, up to units, are
\[
 j_*D_L\doteq\prod_{\xi\in W}D_{\psi\xi},\qquad
 j_*P_L\doteq\prod_{\xi\in W}P_{\psi\xi}.
\]
Use the pulled back character upstairs. For the first identity apply
global and local Shapiro on finite targets to the fiber of the
restriction map. Its degree one consists exactly of the cocycles with
primitives modulo simultaneous coboundaries. Coinduction splits as
the displayed twists since $|W|$ is invertible. Thus the representing
modules add and the Fitting ideals multiply.
For the second identity take a single common sufficiently divisible
weight and the norm pullback of its Hecke character. The complex Euler
products agree by Artin induction, with common omissions. At $p$ the
fields and local factors are copies, since every $\xi$ is trivial
there. A change of phase by a fixed unit only contributes a fixed
group translation and a nonzero scalar. The ratio of period factors
is independent of the finite twist. Removing the weight and inverting
the finite Fourier transforms gives equality up to these same factors
on the power series ring. The scalar belongs to the coefficient field
by comparing one nonzero coefficient. Nonvanishing follows already
from the absolutely convergent high-weight moments. Thus no integral
comparison of periods under base change is required.

Use the higher degree theorem along all lines and divide by the
identity for the plane. Every nonzero point is counted once on each
side and the origin $q$ extra times. Consequently
$(D_\psi^q)=(P_\psi^q)$ over $\La[1/p]$. Cancel the common
nonzero extra Euler factors. Normality gives \eqref{eq:aux}. Proposition~\ref{prop:norm} now applies as before.

\step{The actual module.}
Fix $S=S_\theta$ at the actual conductor. Put $L=M_\theta M_\infty$,
$G=G_{pS}$, $H=\Gal(M_{pS}/L)$, $\mathcal G=G/H$ and
$\mathcal R=O_0[[\mathcal G]]$. Let $X(L)$ be the Galois module of the
maximal abelian pro-$p$ extension of $L$ unramified outside $\Sigma$,
with conjugation action and coefficients extended to $O_0$.
The following argument also applies in the balanced situation of
Section~\ref{sec:rigidity} whenever a strict comparison is given.
First require complete splitting over $L$ at the strict places,
and call this quotient $X^{\rm sp}(L)$. For the tautological
character of $\mathcal G$ one has
\begin{equation}\label{eq:actual}
 0\to X^{\rm sp}(L)\to Y_{\mathcal R}\to
      \bigoplus_{v\in J}O_0[[\mathcal G/\mathcal G_v]]
                       \to O_0\to0 .
\end{equation}
Indeed for the augmentation ideals take $C=(I_G)_H$ with universal
cocycle $z(g)=g-1$. The kernel of $C\to I_{\mathcal G}$ is
$H^{\rm ab,p}\otimes_{\Z_p}O_0$, via $z$. Quotienting by its image
makes $z$ descend, and $g\mapsto g s(\bar g)^{-1}$ modulo commutators,
for a continuous set section $s$ with $s(1)=1$, gives an additive
retraction on the augmentation ideal. Such sections follow by
successive lifts of coset representatives over a countable cofinal
system. All spans here are closed. Kill the local $z(H\cap G_v)$
for $v\in J$ and their translates. This leaves $X^{\rm sp}(L)$ in the kernel. Indeed all inertia
outside $pS$ is already killed and the new relations kill exactly
the indicated decomposition groups.
The new local maps $z_v$ on $\mathcal G_v$ extend linearly to maps
from $\ker(\mathcal R\to O_0[[\mathcal G/\mathcal G_v]])$ to the
quotient of $C$, sending $[y]([g]-1)$ to $[y]z_v(g)$.
This is well-defined by choosing coset representatives and using
the cocycle identity. Adjoining the primitives identifies these maps
with the inclusions in the corresponding free summands of
$\mathcal R^J$. The resulting graph meets the old summand trivially.
Split off the normalization summand by adding $C\to I_{\mathcal G}$
and the coordinates of $\mathcal R^J$. This gives \eqref{eq:actual}.

Take the maximal character quotient by $[g]\mapsto\theta(g)[a(g)]$
and localize in height at most one. Every term to the right of
$Y_{\mathcal R}$ and all its higher Tor groups vanish. Indeed a
decomposition difference killing the term becomes a unit, by local rank
at $p$, actual inertia away from $p$ in characteristic zero, and
infinite cyclotomic Frobenius at the vertical prime.
The same holds for the last trivial term. The kernel of
$X(L)\to X^{\rm sp}(L)$ is itself an image of the same sum of local
permutation modules. The residual local decomposition image is an
unramified procyclic group and local conjugation on it is trivial.
Thus the actual quotient agrees with the strict one in codimension
one. Taking lengths there and extending scalars gives the stated
characteristic ideal. This does not identify the
zeroth Fitting ideal of the actual quotient in higher codimension.

\section*{AI disclosure}
The author set the research direction and suggested relevant literature. For this revision, the author directed the AI tools to simplify the proof and to seek a conceptual explanation of why it works. The author asked the tools to compare approaches and identify the key step that turns divisibility into equality.

The author personally reviewed and understood parts of the earlier argument, in particular the strategy of Eisenstein congruences on $U(2,1)$ retained here. This strategy compares constant terms with the Katz $p$-adic $L$-function and uses positive-index Fourier--Jacobi coefficients to test nonvanishing of the same ordinary family at height-one primes. The author has not verified the entire proof, including the extension to $p=2$.

OpenAI's ChatGPT and Codex were used extensively to develop the mathematical arguments, perform computational checks, and draft, revise and translate the manuscript. Most of the text was AI-generated.

\smallskip\noindent{\small © 2026 Zhu Zhengkang.\quad \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}

\begingroup\small
\Needspace{9\baselineskip}\phantomsection\endgroup

\end{document}